\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Discontinuity of the Potts transition and decay of critical connectivities},pdfauthor={Yan Ru Pei},pdfkeywords={Potts model, random-cluster model, first-order phase transition, critical magnetization, exponential decay, Gaussian domination}}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}

\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{Discontinuity of the Potts transition\\and decay of critical connectivities}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 21, 2026 (version 2)}
\begin{document}
\maketitle

\begin{abstract}
We consider the zero-field nearest-neighbor ferromagnetic \(q\)-state Potts model on \(\Z^d\) for integers \(d,q\ge3\). If \(d\ge27\) or \(q\ge950\), the normalized spontaneous magnetization at the critical point is at least \(10^{-3}\), the pressure has a derivative jump and critical free random-cluster connectivities decay exponentially. Dimension-specific bounds leave \(3{,}130\) pairs outside the result. In dimension three we obtain exponential decay and the same jumps for \(q\ge230\) by counting oriented cuts. In high dimensions we count shortest open paths and use the cost of closing shortcuts to control the Gaussian estimate for one color. In intermediate dimensions we also use the Green function of a walk killed at sites excluded by a shortest path of one color.
\end{abstract}

\section{The jump at the onset of order}
Duminil-Copin \cite[Conjecture~2]{DC} asks whether the Potts transition is discontinuous for every integer \(d,q\ge3\). The question concerns the first appearance of spontaneous magnetization. A jump between two positive values would leave it unanswered.

Give a configuration of \(q\) colors on a finite subset of \(\mathbb Z^d\) the weight
\[
  \exp\!\left(\beta\sum_{\{x,y\}} 1_{\{\sigma_x=\sigma_y\}}\right),
\]
where the sum runs over nearest-neighbor edges and \(\beta\ge0\). There is no external field. Write \(\mathcal P(\beta)\) for the infinite-volume pressure, the limit of the log partition function per vertex. At \(p=1-e^{-\beta}\) let \(\phi_p^0,\phi_p^1\) denote the infinite-volume free and wired random-cluster measures with cluster weight \(q\). The normalized spontaneous magnetization is
\[
 \theta(p)=\phi_p^1(0\leftrightarrow\infty),\qquad
 p_c=\inf\{p:\theta(p)>0\},\qquad \beta_c=-\log(1-p_c).
\]
With color zero on the boundary, the limiting probability of color zero at the origin is \(1/q+(1-1/q)\theta(p)\). Write \(D_r=\{0\leftrightarrow\partial B_r\}\) for the event of reaching graph distance \(r\) from the origin.

\begin{theorem}\label{thm:main}
Let \(d,q\ge3\) be integers. Suppose \(q\ge q_0(d)\), where \(q_0(d)=3\) for \(d\ge27\) and the other sufficient bounds are
\[
\begin{array}{c|rrrrrrrrrrrr}
d&3&4&5&6&7&8&9&10&11&12&13&14\\ \hline
q_0(d)&230&950&225&139&105&90&82&78&76&75&75&75\\[4pt]
d&15&16&17&18&19&20&21&22&23&24&25&26\\ \hline
q_0(d)&76&77&78&79&81&82&84&85&87&89&91&93
\end{array}
\]
Then
\[
 \theta(p_c)\ge 10^{-3},\qquad \sum_{x\in\Z^d}\phi_{p_c}^0(0\leftrightarrow x)<\infty,
 \qquad \mathcal P'_+(\beta_c)>\mathcal P'_-(\beta_c).
\]
There are \(c,C>0\), depending on \(d,q\), such that for every integer \(r\ge1\),
\[
 \phi_{p_c}^0(D_r)\le C\exp(-cr^\alpha),\qquad
 \alpha=\begin{cases}
 \log 2/\log 3& d=5,\quad 225\le q\le246,\\
 1& \text{otherwise}.
 \end{cases}
\]
\end{theorem}

The table gives sufficient conditions for the proof. Its entries need not follow the dependence of the transition on dimension. In particular, \(\sum_{d=3}^{26}(q_0(d)-3)=3130\) counts the pairs left untreated here. They include the three-state model in three dimensions.

\paragraph{Earlier results.}
At each fixed dimension the large-\(q\) theory already yields a discontinuity and exponential decay in the critical free state \cite[Theorem~7.33]{Grimmett}. Our large-\(q\) argument gives an explicit sufficient value of \(q\) over the indicated range of dimensions. Biskup and Chayes \cite[Theorem~2.1 and the discussion following it]{BC} proved a jump close to the mean-field transition for fixed \(q\) and sufficiently large \(d\). Their bound on the magnetization below that jump allows a small positive value.

Graham's preprint \cite[Theorem~1]{Graham} gives a jump of at least \(10^{-3}\) at the onset, finite free susceptibility there and a pressure corner for all integer \(q\ge3\) when \(d\ge10^9\). As Graham observes, together with the classical large-\(q\) theorem this already leaves only finitely many pairs. We use his idea of applying Gaussian domination to one color, his comparison with product measures and his construction of a tree of short crossings. We derive the estimates we need directly. In high dimensions we obtain exponential decay in the radius and the sufficient dimension \(27\).

\paragraph{Why use a shortest path?}
An open path forces all its vertices to have one color. The Gaussian cost of prescribing that color involves interactions between nearby portions of the path. Such near encounters also make it harder for the path to be shortest. For example, a vertex outside the path cannot have open edges to two path vertices more than two steps apart. We keep this restriction when summing over the bonds at that vertex. The resulting negative quadratic term pays for part of the interaction in the Gaussian estimate.

In Section~\ref{sec:adaptive} we also charge contacts when counting possible continuations of the path. This uses the critical coupling bounds of Section~\ref{sec:pressure}. The other sections avoid estimating the critical coupling. Section~\ref{sec:cuts} treats dimension three by comparing the costs of exact color components and their boundaries. Section~\ref{sec:induced} minimizes over paths of one color and imposes a zero potential at the sites where that color is forbidden. In dimension five Section~\ref{sec:soft} retains a partial penalty instead. Section~\ref{sec:field} gives the common field estimate and explains why a crossing bound proves a jump at the onset.

\section{A field bound for one color}\label{sec:field}

We use the Fortuin--Kasteleyn (FK) representation and Edwards--Sokal coloring \cite{Grimmett}. For \(0<p<1\), a set \(\omega\) of open edges has weight
\[
   q^{k(\omega)}\bigl(p/(1-p)\bigr)^{|\omega|},
\]
where \(k(\omega)\) counts all components, including isolated vertices, after any boundary identifications. With free or periodic boundary conditions, cluster colors are independent uniform given the bonds. Given spins the matching edges open independently with probability \(p\), and others stay closed. The conditional opening probabilities \(p\) and \(p/(p+q(1-p))\) according as the endpoints are connected off the edge or not give monotone comparison under increasing boundary wiring, increasing \(p\), and adding edges. In particular the limits from free and wired boxes sandwich all limits on periodic tori for increasing local bond events. Comparison with independent percolation at the two conditional opening probabilities gives \(0<p_c<1\).

For \(\Lambda_l=[-l,l]^d\), let \(a_l\) be the wired box probability of an open path to its boundary from 0. Then \(\theta=\inf_l a_l\) by monotone comparison and taking the wired limit first for paths to a fixed smaller radius, then increasing that radius. Thus \(\theta\) is right continuous. Pinning boundary spins to one color gives normalized magnetization \(a_l\) in that box.

\subsection{Gaussian domination}
Put \(M=2d,\ J=M\beta,\ a=1-1/q\), \(P\) the simple random walk matrix and \(G=\sum_{j\ge0}P^j\). Use cubic periodic tori of even side length tending to infinity, and \(X_x=1_{\{\sigma_x=0\}}\). Let \(E_T,\Pr_T\) refer to the joint spin and bond law on the torus. For any finitely supported real \(f\) with \(\sum_x f_x\ge0\), at fixed \(\beta>0\),
\begin{equation}\label{eq:one}
 \limsup_T E_T\exp\langle f,X-1/q-a\theta\rangle
 \le \exp\{a\langle f,G f\rangle/(2J)\}.
\end{equation}
Here and below \(\theta=\theta(p)\). To prove \eqref{eq:one}, embed spins as coordinate unit vectors and set \(v=e_0-\mathbf1/q\), so \(|v|^2=a\). Write \(P_T\) for the walk kernel on the torus, use counting measure in inner products and take the inverse of \(I-P_T\) on the zero-mean subspace. Gaussian domination for a zero-sum real \(g\) on the torus gives
\[
 E_T e^{\sum g_x(X_x-1/q)}
 \le \exp\{a\langle g,(I-P_T)^{-1}_0g\rangle/(2J)\}.
\]
Indeed, up to a constant the spin weight is \(\exp(-J\langle s,(I-P_T)s\rangle/2)\), since \(|s_x-s_y|^2=2\,1_{\{\sigma_x\ne\sigma_y\}}\). Shift the spin vectors by a deterministic vector field \(h\), replacing \(s\) by \(s-h\). The shifted partition sum is maximal at a constant field. Among shifts valued in the finite range of a given field, take a maximizer with fewest disagreeing edges. Reflect in two parallel bond planes bisecting the torus, one through a disagreement. The Gaussian edge kernel on the shifted vectors is positive semidefinite (expand the exponential of the scalar product), so Cauchy--Schwarz bounds the square of the sum by the product for the two reflected fields. Both maximize, but the mean disagreement count strictly decreases since both seams are now equal across the cut. This proves maximality at constant shifts. Expand the square using \(h=v(I-P_T)^{-1}_0g/J\) to obtain the bound.

\subsection{Removing the constant mode}
Take \(g=f-(\sum_x f_x)/|T|\). The quadratic form converges to \(\langle f,G f\rangle\) by Fourier sums, since the denominator \(1-d^{-1}\sum_i\cos t_i\) is comparable near zero to \(|t|^2\) for fixed \(d\), and dyadic shells of radius \(r\) contribute \(O_f(r^{d-2})\).

For fixed \(l\), the spatial mean of \(X\) exceeds \(1/q+a a_l+\epsilon\) with probability tending to zero. Indeed the conditional probability of color 0 at a center given the spins outside the box interior is at most \(1/q+a a_l\). In FK this boundary assignment conditions the wired law on the decreasing event excluding connections between unlike boundary spins (before identifications). Clusters missing the boundary still have uniform color. Partition centers into a bounded number of classes at mutual toroidal sup-norm distances greater than \(2l\), for instance use tori with side divisible by \(2l+2\) for this step or greedily color the bounded-degree proximity graph and discard classes of size below \(\sqrt{|T|}\). Bound each class separately, exposing its sites successively. All earlier observations of that class are outside the next box. Each class sum is dominated by independent Bernoulli trials at the stated bound. The discarded sites occupy a vanishing fraction of the torus. Bernoulli concentration and a union bound over the remaining classes prove the assertion.

On the exceptional tail the original exponential is bounded by \(e^{\|f\|_1}\). On the complement, since the total mass is nonnegative, replacing the spatial mean by \(1/q+a\theta\) in the exponent costs at most \(\|f\|_1[a(a_l-\theta)+\epsilon]\). Apply the zero-sum inequality and take the torus limit at fixed \(f,l,\epsilon\), then let \(l\) grow and \(\epsilon\) decrease. This proves \eqref{eq:one}. For \(\theta=0\), applying \eqref{eq:one} to \(tf\) as \(t\downarrow0\) also gives
\[
 \limsup_T \operatorname{Var}_T\langle f,X\rangle\le a\langle f,G f\rangle/J,
\]
since torus means equal \(1/q\) and the variable is uniformly bounded. This variance estimate holds for every real finitely supported field by changing its sign if necessary.

\subsection{A walk estimate}
Put \(s=d^{-1}\sum_i\cos U_i\) with independent uniform angles on \([-\pi,\pi]\), and \(b(t)=E\exp[-t(1-\cos U_1)]\). The power series gives \(b(t)\le e^{-t+t^2/4}\). For \(t\ge1\), \(b(t)\le0.466/\sqrt t\). In fact set \(I_0(t)=e^t b(t)=\sum_{k\ge0}(t^2/4)^k/(k!)^2\), \(u=I_0'/I_0\).

The series implies \(u'=1-u/t-u^2,\ u(1)<1/2\), and \(b(1)<0.466\). At \(u=1-1/(2t)\), the derivative is \(1/(4t^2)\), less than the barrier derivative. Thus \(\sqrt t b(t)\) is decreasing on this range.
For \(t\ge4\) we may use \(b(t)\le0.415/\sqrt t\). Indeed \(b(4)<0.2075\) by summing \(I_0(4)\) through degree \(k=8\), bounding the tail from \(k=9\) by a geometric series of ratio \(4/100\), and taking the terms of \(e^4\) through degree 12 as a lower bound.

\subsection{The two boundary conditions}
\begin{lemma}\label{lem:onset}
Fix \(d,q\). Suppose there are \(C,c,\alpha,\epsilon>0\) such that
\[
 \phi^0_p(D_r)\le C e^{-cr^\alpha}\quad(r\ge1)
\]
for \(0<\beta<\beta_c+\epsilon\) whenever \(\theta(p)\le0.001\). Then the same bound holds at \(p_c\), the free susceptibility there is finite, \(\theta(p_c)\ge0.001\) and the pressure has distinct one-sided derivatives at \(\beta_c\).
\end{lemma}
\begin{proof}
It suffices to prove the hypothesis for a subsequential limit of torus probabilities, since every such limit dominates the free law. Below \(p_c\) we have \(\theta=0\). For every fixed radius the bound reaches the free law at \(p_c\) by left continuity on increasing cylinder events, using the supremum over free finite boxes. Polynomial volume growth now gives the susceptibility assertion.

For completeness the free and wired laws agree except for at most countably many \(\beta\). The normalized log partition sums on cubes with free or pinned spins tend to the same convex pressure, by tiling and bounding missing edges and boundary changes by surface costs. For fixed cube side \(l\), the free pressure liminf is at least the \(l\)-cube pressure, and its limsup at most that pressure plus \(d\beta/l\), by filling with disjoint cubes and leaving a vanishing fraction of sites. Pinning the rim loses at most its size times \(\log q+2d\beta\) in the log partition sum.

For \(p>0\) the finite derivatives tend in each case to \(d\phi^i_p(\omega_{\{0,e_1\}}=1)/p\) for \(i=0,1\), by Edwards--Sokal and the volume comparison for the local bond indicator on a bulk edge enclosed in a fixed smaller box, then increasing that box. Both limits are subgradients, so at differentiability the edge densities coincide (bond opening has the additional factor \(p\)). Stochastic ordering then implies equality of the entire measures by monotone coupling.

If \(\theta(p_c)<0.001\), right continuity supplies \(p>p_c\) arbitrarily close with \(\theta(p)<0.001\) and \(\beta<\beta_c+\epsilon\), chosen at pressure differentiability. The uniform bound rules out free percolation, contradicting wired percolation and equality. At \(p_c\) the two measures therefore differ, so the two subgradients differ by the same coupling argument.
\end{proof}

\section{An ordered trial and the critical coupling}\label{sec:pressure}

\begin{lemma}\label{lem:caps}
For each \(M=2d\ge54\) and integer \(q\ge3\) there is an \(\varepsilon>0\)
such that \(J=M\beta<B_q\) whenever \(0<\beta<\beta_c+\varepsilon\), where
\[
 B_3=2.835,\qquad B_4=3.46,\qquad B_5=3.88,\qquad
 B_q=2.4\log q\quad(q\ge6).
\]
\end{lemma}

Below the onset we bound the pressure from above by summing the spins
on one sublattice and controlling the variance of the neighboring color
fractions. For \(q\ge4\) a product measure gives a sufficient lower bound.
At \(q=3\) we need a gain of order \(J^2/M\) over the product trial.

\subsection{The walk and the pressure below the onset}

Let \(s=d^{-1}\sum_{i=1}^d\cos t_i\) be the walk symbol with independent
uniform angles on \([-\pi,\pi]\). We have
\[
 \E s^{2k}\le (2k-1)!!\,M^{-k}\quad(k\ge1),\qquad
 \E(1-|s|)^{-2}\le49.
\]
Indeed, the series
\(\E e^{z\cos t_i}=\sum_{j\ge0}(z^2/4)^j/(j!)^2\)
is bounded coefficient by coefficient by \(e^{z^2/4}\). Taking the
product at \(z/d\) gives the moment bound by comparison with
\(e^{z^2/(2M)}\). By symmetry and the arithmetic-geometric mean
inequality applied to \(1-\cos t_i\ge 2(t_i/\pi)^2\),
\[
 \E(1-|s|)^{-2}
 \le 2\E(1-s)^{-2}
 \le \tfrac12\left(\int_0^1 x^{-4/d}\,dx\right)^d
 \le \tfrac12(27/23)^{27}<49.
\]
The last bound follows since \(-d\log(1-4/d)\) decreases by its series.

Fourier inversion for the return probabilities gives
\(h=G(0,0)-1=\E[s^2/(1-s^2)]\). Expand through \(s^{10}\).
Cauchy--Schwarz bounds the expectation of the remainder
\(s^{12}/(1-s^2)\) by \(7\sqrt{23!!}/M^6\), since
\(1-s^2\ge1-|s|\). Thus
\begin{equation}\label{pressure:walk}
 Mh\le 1+\frac3M+\frac{15}{M^2}+\frac{105}{M^3}
          +\frac{945}{M^4}+\frac{3941000}{M^5}<1.071.
\end{equation}
Here \(23!!=316234143225<563000^2\). At \(M=54\) the five added
terms are bounded above by \(.05556,.00515,.00067,.00012,.00859\),
respectively. In particular \(h<.02\).

Fix \(0<\beta<\beta_c\) and use even cubic tori of side at least four.
Write \(F_T=|T|^{-1}\log Z_T\) for the spin pressure and \(Y_i\) for the
fraction of neighbors of the origin of color \(i\). Let \(u_*\) be the
uniform probability vector. The Green energy of \(P(0,\cdot)\) is
\((PGP)(0,0)=h\), since \(P(0,0)=0\). As \(\theta=0\), summing the
variance bound of Section~\ref{sec:field} over all colors gives
\[
 \limsup_T E_T\|Y-u_*\|^2\le(q-1)h/J.
\]

For \(\sum_i x_i=0\), put \(L(x)=\log(q^{-1}\sum_i e^{x_i})\) and
\(\ell=\log 2\). We claim
\[
 L(x)\le c_q\|x\|^2,\qquad c_3=\frac1{8\ell},\qquad c_q=\frac14
 \quad(q\ge4).
\]
In fact, with \(z_i=e^{x_i}/\sum_j e^{x_j}\), the Hessian of \(L\)
is \(\operatorname{diag}(z)-zz^\top\), with absolute row sums
\(2z_i(1-z_i)\le1/2\). Thus its operator norm is at most \(1/2\).
Since \(L(0)=0\) and \(\nabla L(0)=u_*\), integration along the segment
from zero gives the bound with \(1/4\).

For three colors maximize \(L\) at fixed nonzero norm in the centered
plane. The multipliers for the two constraints give \(e^{x_i}=A+B x_i\)
for constants \(A,B\). Strict convexity allows at most two distinct
coordinates. Up to permutation the vector is \((2t,-t,-t)/3\) for
some real \(t\). It suffices to prove
\[
 H(t)=\log((2+e^t)/3)-t/3-t^2/(12\ell)\le0.
\]
We have \(H(0)=H(2\ell)=0\) and \(H'\) vanishes at \(0,\ell,2\ell\).
Since
\[
 H''(t)=\frac1{4\cosh^2((t-\ell)/2)}-\frac1{6\ell}
\]
has at most two zeros, Rolle's theorem shows that these are all the
zeros of \(H'\) and each is simple. As \(H'\) is positive near
\(-\infty\), the maxima are at \(0\) and \(2\ell\), as required.

Sum over the even spins first. Each even site contributes the factor
\(\sum_i e^{JY_i}\) with \(Y\) translated to that site. Hence
\(\log Z_T\) is the entropy of the odd marginal plus the expected sum
of the logarithms of these factors under that marginal. Its entropy
is at most \((|T|/2)\log q\). Consequently
\begin{align*}
 F_T&\le\log q+\frac{J}{2q}+\tfrac12 E_T L(J(Y-u_*)),\\
 \limsup_T F_T&\le\log q+\frac J2\bigl(1/q+c_q(q-1)h\bigr).
\end{align*}

\subsection{An ordered lower bound for three colors}

For a general Bethe lower bound for ferromagnetic Potts models see
\cite[Theorem~5.2]{Ruozzi}. The ordered trial below also follows directly from the regular-graph bound of Bencs, Borb\'enyi and Csikv\'ari \cite[Lemma~2.3 and Theorem~3.41]{BBC}. Their proof uses a nonnegative expansion at an optimizing direction. We include a direct derivation to track the correction needed for the critical coupling. We first optimize the majority weight over a one-sided
interval to control the signs in an expansion of the edge factors.

Consider any nonempty finite simple \(M\)-regular graph \((V,E)\)
with \(M\ge1\) and \(\beta>0\). Write \(K_{ij}=1+\tau\1_{\{i=j\}}\)
with \(\tau=e^\beta-1\) for the three-color edge weight. For
\(1/2\le u\le1\) set
\[
 w=(1-u)/2,\quad v=(u,w,w),\quad r=Kv,\quad
 D=v^\top r,\quad S=\sum_i r_i^M.
\]
We will show that the pressure \(F=|V|^{-1}\log Z\) satisfies
\begin{equation}\label{pressure:trial}
 F\ge\Phi(u):=\log S-\tfrac M2\log D,\qquad 1/2\le u<1.
\end{equation}

To see the correspondence with \cite{BBC}, group the two minority colors. The resulting vertex weights are \(1,2\) and the edge matrix \(N\) has diagonal \(1+\tau,1+\tau/2\) and off-diagonal entries one. Write \(N=AA^\top\) and \(h=(u,1-u)^\top\). The unit direction \(A^\top h/\sqrt{h^\top Nh}\) in their angular maximum gives \(S/D^{M/2}\).

Take a maximizer \(U\) of \(\Phi\) on \([u,1]\) and evaluate the
quantities above at \(U\). Differentiating, using \(r_i=1+\tau v_i\),
gives
\begin{align*}
 \frac{SD}{M\tau}\Phi'(U)
 &=D(r_0^{M-1}-r_1^{M-1})-S(U-w)\\
 &=(r_0+2r_1)(w r_0^{M-1}-U r_1^{M-1}).
\end{align*}
The derivative is negative at \(1\), so \(U<1\). At either an interior
maximum or the left endpoint we have \(\Phi'(U)\le0\). Define
probabilities
\[
 \pi_i=v_i r_i/D,\qquad \nu_i=r_i^M/S.
\]
The derivative sign gives \(\nu_0/\nu_1\le\pi_0/\pi_1\), hence
\(\nu_0\le\pi_0\) by symmetry of the last two colors. Also
\(\pi_0\ge U\ge1/2\) since \(r_0\ge r_1\).

Set \(R_{ij}=D K_{ij}/(r_i r_j)\). Then \(R\) is positive definite
and \(R\pi=\1\). Cauchy--Schwarz in the \(R\) inner product, with
\(\pi^\top R\pi=1\), gives \(R-\1\1^\top\) positive semidefinite
with \(\pi\) in its kernel. This matrix commutes with the interchange
of the last two colors. In the plane orthogonal to \(\pi\) the symmetric
and antisymmetric directions are spanned by \(f\) and \(g\) below,
respectively. Thus,
writing \(m=\pi_0\),
\[
 R=\1\1^\top+\lambda ff^\top+\mu gg^\top,\qquad
 f=(m-1,m,m),\quad g=(0,1,-1),\qquad \lambda,\mu\ge0.
\]
All moments \(\E_\nu[f^k g^j]\) for integers \(k,j\ge0\) are
nonnegative. They vanish for odd \(j\) and equal \((1-\nu_0)m^k\)
for positive even \(j\). For \(j=0\) only odd \(k\) need checking,
and then
\[
 \E_\nu f^k=(1-\nu_0)m^k-\nu_0(1-m)^k
 \ge(1-m)m^k-m(1-m)^k\ge0.
\]

Each vertex supplies \(M\) factors of \(r_{\sigma_x}\) on undoing
the edge normalization. It follows that
\[
 Z=e^{|V|\Phi(U)}\E_{\nu^{\otimes V}}
       \prod_{\{x,y\}\in E}R_{\sigma_x\sigma_y}.
\]
Expand each edge into the three terms above. Independence expresses
each expectation as a product of the nonnegative vertex moments
times nonnegative coefficients. Choosing the constant term on every
edge gives one. This proves \(F\ge\Phi(U)\ge\Phi(u)\).

Now take \(u=2/3\), so \(v=(2/3,1/6,1/6)\) and \(D=1+\tau/2\).
By Jensen's inequality,
\(\log S\ge\operatorname{Ent}(v)+M\sum_i v_i\log r_i\), where
\(\operatorname{Ent}(v)=-\sum_i v_i\log v_i\). Thus
\eqref{pressure:trial} gives
\begin{align*}
 F&\ge\log3-\ell/3+M A(\beta),\\
 A(x)&=\tfrac23 L_{2/3}(x)+\tfrac13 L_{1/6}(x)-\tfrac12 L_{1/2}(x),
 \qquad L_c(x)=\log(1-c+c e^x).
\end{align*}
We have \(A(0)=0,\ A'(0)=1/4,\ A''(0)=5/72\). For \(z=L_c'(x)\)
the third derivative \(L_c'''(x)=z(1-z)(1-2z)\) has absolute value
at most \(1/(6\sqrt3)\). On \(0\le x\le.065\) we have
\(L_{1/6}'(x)\le1/2\le L_{1/2}'(x)\), so the last two terms
contribute nonnegatively to \(A'''\). Hence \(A'''\ge-1/(9\sqrt3)\).
Taylor's theorem yields, for \(0<\beta\le.065\),
\begin{equation}\label{pressure:gain}
 F\ge\log3-\ell/3+\frac J4+.034\,\frac{J^2}{M},
\end{equation}
since \(5/144-.065/(54\sqrt3)>5/144-.065/90=.034\).

\subsection{Comparison at the endpoints}

\begin{proof}[Proof of Lemma~\ref{lem:caps}]
The logarithms needed below satisfy
\[
 \begin{aligned}
 .69314&<\log2<.69315,&\qquad 1.09861&<\log3<1.09862,\\
 1.60943&<\log5<1.60944,& 1.94590&<\log7<1.94592.
 \end{aligned}
\]
They follow by reducing the arguments by powers of two to
\(1\le x\le2\) and putting \(z=(x-1)/(x+1)\) in
\[
 0\le\log x-2\sum_{j=0}^{12}\frac{z^{2j+1}}{2j+1}
 \le\frac{2z^{27}}{27(1-z^2)}.
\]

Suppose first that \(q=3\). For each \(0<\beta<\beta_c\) with
\(\beta\le.065\), compare \eqref{pressure:gain} on the tori with
the upper bound \(\log3+J/6+Jh/(8\ell)\) on \(\limsup_T F_T\).
By \eqref{pressure:walk} and maximization of a quadratic,
\[
 M(J-4\ell)\le 12J\left(\frac{1.071}{8\ell}-.034J\right)
 \le \frac{3(1.071)^2}{.034(8\ell)^2}<3.30.
\]
Indeed the numerator is \(3.441123\) and the denominator exceeds
\(1.045\). Put \(J_0=4\ell+3.30/M<2.834\). Since \(J_0/M<.065\),
if \(M\beta_c\ge J_0\) we could take \(J\uparrow J_0\) through
subcritical values. The fixed upper bound strictly below \(3.30\)
makes this impossible.

For \(q\ge4\) take \(0<\beta<\beta_c\). Comparing the Gibbs law with
the product law of one-site distribution \(\pi\) by nonnegativity
of relative entropy gives
\[
 F_T\ge\operatorname{Ent}(\pi)+\tfrac J2\|\pi\|^2.
\]
For \(4\le q\le7\) give one color mass \((q-1)/q\) and each other
color mass \(1/[q(q-1)]\). Then
\[
 \log q-\operatorname{Ent}(\pi)=\frac{q-2}q\log(q-1),\qquad
 \|\pi\|^2-\frac1q=\frac{(q-2)^2}{q(q-1)}.
\]
Comparison with the upper bound on \(\limsup_T F_T\) gives
\[
 J\le
 \frac{2(q-1)\log(q-1)}{q-2}
 \left(1-\frac{q(q-1)^2h}{4(q-2)^2}\right)^{-1}.
\]
At \(h=.02\) the factors in parentheses are
\(.955,43/45,61/64,.9496\), respectively. Thus \(J\) is bounded
above by \(3.452,3.870,2.357\log6,2.33\log7\), respectively.

For \(8\le q\le26\) use a point mass. The function
\(1/q+.005(q-1)\) is convex with endpoint values \(.16\) and
\(1/26+.125<.164\). Hence \(J/2\le\log q+.164J/2\), giving
\(J\le2\log q/(1-.164)<2.4\log q\).

Finally, let \(q\ge27\) and suppose \(J\ge2.39\log q\). The expected
fraction \(u_T\) of matching edges is \(E_T Y_{\sigma_0}\), by
translation invariance. For any \(t>0\), the field bound of
Section~\ref{sec:field} for each color with field \(tP(0,\cdot)\)
gives
\begin{align*}
 \limsup_T u_T
 &\le \limsup_T E_T\max_i Y_i\\
 &\le \frac1q+\limsup_T\frac1t\log\sum_i E_T e^{t(Y_i-1/q)}
 \le\frac1q+\frac{\log q}t+\frac{aht}{2J}.
\end{align*}
Optimizing in \(t\) bounds this by
\[
 \frac1q+\sqrt{\frac{2ah\log q}J}
 \le\frac1{27}+\sqrt{\frac{.04}{2.39}}<.1665.
\]
The point mass gives \(F_T\ge J/2\), while the Gibbs entropy bound
gives \(F_T\le\log q+Ju_T/2\). Thus
\(J\le 2\log q/(1-.1665)<2.4\log q\). The alternative
\(J<2.39\log q\) also leaves a fixed margin.

All the bounds give \(M\beta_c<B_q\) by taking subcritical limits
for fixed \(d,q\). Continuity of \(M\beta\) gives the asserted
interval.
\end{proof}

\section{Counting open geodesics in high dimensions}\label{sec:adaptive}

Fix \(d\ge27\) and \(q\ge3\). Throughout this section suppose that \(\beta>0\), \(\theta(p)\le0.001\) and \(J=M\beta\le B\), where the bounds of Lemma~\ref{lem:caps} are
\[
 B=\begin{cases}
 2.835 & q=3,\\
 3.46 & q=4,\\
 3.88 & q=5,\\
 2.4\log q & q\ge6.
 \end{cases}
\]
We will prove exponential decay of \(\limsup_T\Pr_T(D_r)\) under these hypotheses. A vertex close to several parts of a geodesic restricts the bonds that can open there. It also offers fewer ways to extend the geodesic without creating a chord. We use both effects, the first in the probability of a fixed path and the second in the count of paths.

\subsection{A tree of path segments}

Set \(n=800M\), \(m=n-1\) and
\[
 R_0=n,\qquad R_{j+1}=2R_j+n\lceil(3/2)^j\rceil.
\]
Dividing the recursion by \(n2^{j+1}\) and summing gives \(n2^j\le R_j\le4n2^j\). For a related use of summable relative gaps see \cite[Section~7]{PT}.

Fix \(k\ge0\) and take a torus of side greater than \(10R_k\). On \(D_{R_k}\) take a shortest open path from \(0\) to the sphere of radius \(R_k\). It stays in the ball, so the path and its neighbors lift to \(\Z^d\). Each subpath, in either direction, is shortest in the open graph between its ends. Given a segment with ends \(x,y\) at graph distance \(R_{j+1}\) in the lattice, follow it from each end toward the other until first reaching distance \(R_j\) from that end. The two resulting segments lie in balls at mutual distance at least \(n(3/2)^j\).

Iterate down to height zero. Keep the first \(m\) edges of each of the \(L=2^k\) leaves. Their vertex sets are disjoint, with union \(A\) of size \(N=nL\). At a split of height \(j+1\) the displacement \(y-x\) determines the two child starts given the parent start. The number of possible displacements is at most
\[
 2^d\binom{R_{j+1}+d}{d}\le(2e\cdot12801\cdot2^j)^d
\]
by counting absolute coordinates and signs. There are \(L/2^{j+1}\) such splits. Since \(\sum_{j\ge0}2^{-j-1}=\sum_{j\ge0}j2^{-j-1}=1\), the log count of all displacements divided by \(N\) is at most
\[
 \frac{\log(4e\cdot12801)}{1600}<0.0075.
\]
It remains to count the leaf paths and estimate their joint probability. We may require color zero at the origin at a cost of one factor \(q\) by Edwards--Sokal coloring. This requires color zero on all of \(A\).

\subsection{Contacts and a walk killed on reaching the path}

Fix a possible collection of leaf paths. Write \(I\) for the number of lattice edges internal to \(A\) and \(H=I-mL\) for the number of chords. Each chord must be closed. For \(w\notin A\) write \(k_w\) for the number of its neighbors in \(A\). They belong to a single leaf if \(k_w>0\). Any two open edges from \(w\) to the leaf must meet path vertices exactly two indices apart, by bipartiteness and minimality. Three open edges are impossible.

Forced closures along selected paths also appear in the percolation literature. Balister and Bollob\'as \cite[p.~13 of the author manuscript]{BB} count the missing fourth edge of a square. In site percolation, Ashton \cite[Definition~3.1 and Lemma~3.3(c)]{Ashton} rules out occupied sites that would shorten a path. Here we sum the allowed bond subsets at an exterior vertex, conditionally on its spin.

Let \(c_w\) count unordered pairs of neighbors of \(w\) on the path with index difference two. They are consecutive on the list of contacts, so \(c_w\le k_w-1\) when \(k_w>0\). Each two-step subpath has at most one common neighbor of its endpoints besides its own midpoint. Thus
\[
 \sum_w c_w\le (n-2)L\le N,\qquad \sum_w k_w=MN-2I .
\]
Here and below the contact sums are over the exterior \(U=A^c\). Put
\[
 t=e^\beta-1,\qquad b_w=\log(1+k_wt+c_wt^2),\qquad
 f=b/J,\qquad g=\1_U P\1_A ,
\]
with \(b=0\) on \(A\). By the binomial expansion \(b_w\le\beta k_w\), so \(0\le f\le g\).

We first choose the values on \(A\) of a signed field with exterior values \(f\). Put \(K=\sum_{j\ge0}P_{UU}^j\), the Green kernel of the walk killed on reaching \(A\), and extend vectors by zero outside their domains. Define
\[
 H_f=P_{AU}Kf,\qquad W_f=f-H_f,\qquad
 x=\frac{\langle f,Kf\rangle}{N},\qquad y=\frac{\langle f,Gf\rangle}{N}.
\]
By symmetry \(H_f\) gives the first hitting distribution on \(A\) from initial mass \(f\). Hence \(0\le\sum W_f\le\sum f\le N\). Splitting expected visits at that hit gives \(Gf=Kf+GH_f\), including on \(A\). Thus \(GW_f\) vanishes on \(A\), and
\[
 \langle W_f,GW_f\rangle=Nx,\qquad \langle H_f,GH_f\rangle=N(y-x).
\]
In particular \(W_f\) minimizes the Green energy over interior continuations, by orthogonality to fields on \(A\).

We need the quantitative bound
\begin{equation}\label{adaptive:killed}
 x\le F(y),\qquad F(z)=\frac{z}{1+z}\quad(z\ge0).
\end{equation}
Indeed \(e_A=(\mathrm{Id}-P)\1_A+W_g\) is supported on \(A\) and \(Ge_A=1\) there by transience. Since \(G\) is positive definite on finite fields,
\[
 0<\frac{\langle e_A,Ge_A\rangle}{N}
 =\frac{\sum e_A}{N}
 =1-\frac{\langle\1_A,P\1_A\rangle+\langle g,Kg\rangle}{N}
 \le1-x .
\]
Also \(\sum H_f=\langle g,Kf\rangle\ge Nx\). Cauchy--Schwarz for \(G\) applied to \(H_f,e_A\) gives \(x^2\le(y-x)(1-x)\), proving \eqref{adaptive:killed}.

Let \(\mathcal E\) require the retained sites to have color zero, their path bonds to be open, the chords closed and the open contacts to obey the pair restriction above. Condition on exterior spins and remove all exterior-only weights. The conditional probability of \(\mathcal E\) has numerator at most
\[
 p^{mL}\exp\{\beta mL+\langle b,X\rangle\}.
\]
Indeed each closed chord cancels its matching weight. At a matching exterior vertex the remaining weights of allowed bond sets are \(1,t,t^2\) according to their size, giving \(e^{b_w}\) in total. At a nonmatching vertex the factor is one.

With the same denominator, the conditional expectation of
\(\exp\{J\langle W_f,X-1/q\rangle\}\) has numerator at least
\[
 q^N\exp\{\beta(I+\textstyle\sum_w k_w)/q+\langle b,X-1/q\rangle\}.
\]
This follows by Jensen's inequality with independent uniform colors on \(A\). Each incident edge matches with mean \(1/q\), and the centered interior field has mean zero. Compare the two numerators and average over the original exterior marginal. Applying the signed field bound of Section~\ref{sec:field} to \(JW_f\) in the unconditioned law gives
\begin{align*}
 \limsup_T\Pr_T(\mathcal E)
 &\le p^{mL}q^{-N}
 \exp\{a\beta mL-\beta H/q+0.001aJN+NC\},\\
 C&=\frac{1}{qN}\sum_w(b_w-\beta k_w)+\frac{aJ}{2}x .
\end{align*}
The term \(-\beta H/q\) comes from retaining the full \(I\) in Jensen's inequality.

\subsection{An adaptive count of paths}

Set \(D=\min(J,1+J/q)\) and \(\lambda=D/M\). With the displacements fixed, generate the leaves independently as follows. Given a prefix \(v_0,\ldots,v_j\), \(j<m\), give each neighbor \(w\) of \(v_j\) outside the prefix weight
\[
 e^{-\lambda h_j(w)},\qquad
 h_j(w)=\#\{i<j:v_i\sim w\}.
\]
Choose proportionally to these weights, whose sum is \(Z_j\). A stuck prefix fails. This defines a subprobability on the collections of paths under consideration. Each chord contributes once to \(h_j(v_{j+1})\), on arrival at its later endpoint. Hence to count a collection with weight one we multiply its proposal probability by \(e^{\lambda H}\prod Z_j\), with the product over all steps of all leaves.

The initial normalizer is \(M\). At subsequent steps start with \(M-1\) candidates, excluding the predecessor. Every chord removes one more candidate on departure from its later endpoint, except for chords ending at the terminal vertex. These exclusions total at least \(H-ML\). Separately, each \(w\in U\) is available at every contact where a step is taken. In order of contact the corresponding \(h_j(w)\) run from zero to \(k_w-1\), with the last term missing if the terminal vertex touches \(w\). In the sum of weight deficits
\[
 S=\sum_w\sum_{h=0}^{k_w-1}(1-e^{-\lambda h})
\]
at most \(ML\) terms are thus missed, each at most one. All other deficits may be ignored. Using \(\log(1-z)\le-z\) and dividing the exterior deficits by \(M\) gives
\[
 \prod Z_j\le [M(M-1)^{m-1}]^L
 \exp\left\{-\frac{H-ML}{M-1}-\frac{S}{M}+L\right\}.
\]
After multiplication by the probability bound the coefficient of \(H\) is \(\lambda-\beta/q-1/(M-1)\le0\). The terminal losses cost less than \(3L\). Using \(M/[q(M-1)]\le1\) and summing the proposal probabilities, we obtain
\begin{equation}\label{adaptive:rate}
 \begin{split}
 \limsup_T\Pr_T(D_{R_k})&\le q\exp\{N\sup\mathcal R\},\\
 \mathcal R&=\frac mn\log\frac{(M-1)p e^{a\beta}}q
 +0.0075+\frac3n+0.001aJ+C-\frac{S}{MN}.
 \end{split}
\end{equation}
The supremum is over possible collections, including the displacements. At fixed height all unions before taking the torus limit are finite.

Write \(r=\|f\|_2^2/N\) and \(u=Jr\). For \(q\le44\) we claim
\begin{equation}\label{adaptive:loss}
 C-\frac{S}{MN}\le \frac{cJ^2}{qM}+\frac{D}{2M}+\frac{aJ}{2}x
 -\frac12\left(\frac Jq+\frac{\rho D}{J}\right)u ,
\end{equation}
where \((c,\rho)=(0.511,0.94)\) for \(q=3\) and \((0.56,0.82)\) otherwise. In this range \(\beta\le0.17\), and for \(q=3\) we have \(\beta\le0.0525\). Since \(t-\beta\le\beta^2/[2(1-\beta/3)]\) by the series, we have \(t\le1.1\beta\), \(t-\beta\le0.54\beta^2\), improving to \(1.027\beta\), \(0.51\beta^2\) respectively for \(q=3\). Thus \((\beta/t)^2\ge\rho\).

For \(\ell=k_w\), the contribution to \(S\) is at least
\[
 \sum_{h=0}^{\ell-1}\frac{\lambda h}{1+\lambda h}
 \ge\frac{\lambda}{2}\left(\frac{\ell^2}{1+\ell t}-\ell\right)
 \ge\frac{\lambda}{2}\left(\frac{\log^2(1+\ell t)}{t^2}-\ell\right).
\]
Here \(\lambda\le\beta\le t\), and the last step uses \(2\sinh(z/2)\ge z\) for \(z=\log(1+\ell t)\). Since \(b_w\le\log(1+(1+t)\ell t)\le(1+t)z\),
\[
 b_w^2-z^2\le 2b_w\frac{c_w t^2}{1+\ell t}\le c_w t^2
\]
by \(2(1+t)/e<1\). We have \(\sum_w(k_w+c_w)\le MN\) since \(2mL\ge N\). Summing gives \(S/(MN)\ge (D/2)(\rho r-1/M)\).

Finally, expanding \(e^{b_w}\) yields
\[
 b_w-\beta k_w\le k_w(t-\beta)+c_wt^2-b_w^2/2.
\]
The two positive terms summed over \(w\) cost at most \(cMN\beta^2\). Indeed \(m/n\ge0.9999\), so the coefficient is at most
\(0.54(1-1.9998/M)+1.1^2/M<0.56\), or
\(0.51(1-1.9998/M)+1.027^2/M<0.511\) for \(q=3\).
This proves \eqref{adaptive:loss}. For all \(q\) we also have \(C\le aJx/2\).

\subsection{Bounds on the field and its Green energy}

We prove uniformly in the height that
\begin{equation}\label{adaptive:walk}
 r\le0.31,\qquad y\le2.6r+0.008,\qquad
 u\le0.8\quad\text{if }q\le1000,
\end{equation}
where only the last bound requires the restriction on \(q\).
Put \(r_i=\langle\1_A,P^i\1_A\rangle/N\).

\paragraph{Sites at distance two.}
For a uniform site \(V\) on one leaf let \(\Delta\) be the mean number of other sites of that leaf at distance two from \(V\). In a fiber formed by varying one coordinate the moves \(\pm2e_i\) give two line grids. In a fiber varying two coordinates the moves \(\pm e_i\pm e_j\) give two square grids, using the half-sum and half-difference coordinates on each parity class.

On \(l\) selected vertices of a grid the mean induced degree is at most \(\log_2 l\). Indeed cut along a coordinate into two nonempty parts of proportions \(v,1-v\), with at most \(l\min(v,1-v)\) edges across the cut. Induction from a singleton works because the binary entropy in bits is at least \(2\min(v,1-v)\) by concavity. The bound persists for disjoint grids by averaging. For each set \(S'\) of one or two coordinates, the mean log size in bits of the fiber through \(V\) is
\[
 \mathcal H(V_{S'}\mid V_{(S')^c})
 \le\sum_{i\in S'}\mathcal H(V_i\mid V_1,\ldots,V_{i-1})
\]
by the chain rule and reduction of entropy under conditioning. Each coordinate occurs \(d\) times, giving \(\Delta\le d\log_2 n\). Different leaves cannot communicate in two steps, and off the diagonal at most two two-step walks reach each endpoint. Thus
\[
 r\le r_2\le \frac1M+\frac{2d\log_2 n}{M^2}
 =\frac{1+\log_2(800M)}M<0.31,
\]
using \(f\le P\1_A\) and decrease of the last expression for \(M\ge54\).

\paragraph{The Green multiplier.}
For \(-1<s<1\),
\[
 \frac1{1-s}\le 2.6+31\,\frac{s^{12}}{1-s^2}.
\]
For \(8/13<s\le0.7\), maximize \((s-8/13)/s^{12}\) at \(96/143\). The required coefficient is at most \(2.6\cdot1.7\cdot(8/143)(143/96)^{12}<31\). For \(s\ge0.7\) the product \((1+s)(s-8/13)/s^{12}\) decreases by logarithmic differentiation. Apply the inequality to the walk symbol \(s=d^{-1}\sum_i\cos U_i\) in Fourier space. Expand the remainder and use nonnegative entries of the walk kernels to replace \(f\) by \(P\1_A\) on both sides of each quadratic form. This gives
\[
 y\le2.6r+31\sum_{j\ge7}r_{2j}.
\]

For a site \(z\) at distance \(2b\le2j\) from zero, a walk to \(z\) needs \(|z_i|\) steps in the prescribed direction in coordinate \(i\), plus \(l_i\) steps each way, with \(\sum_i l_i=j-b\). Hence
\begin{align*}
 P^{2j}(0,z)
 &=\frac{(2j)!}{M^{2j}}\sum_{\sum l_i=j-b}
 \prod_i\frac1{(|z_i|+l_i)!\,l_i!}\\
 &\le\frac{(2j)!}{M^{2j}}\frac{d^{j-b}}{(j-b)!}
 =\frac{(2j-1)!!}{M^j}\frac{2^b j!}{M^b(j-b)!}.
\end{align*}
For \(7\le j\le26\) the last factor decreases with \(b\) since \(2j<M\). Only the starting leaf is within reach. Use the diagonal, the mean bound \(\Delta\) at distance two and at most \(n/2\) further sites of the starting parity. Then
\begin{align*}
 r_{2j}&\le\frac{(2j-1)!!}{M^j}
 \left(1+j\log_2(800M)+\frac{1600j(j-1)}M\right)\\
 &\le T_j:=\frac{(2j-1)!!}{54^j}
 \left(1+17j+\frac{1600j(j-1)}{54}\right),
\end{align*}
since \(M^{-j}\log_2(800M)\) decreases and \(43200<2^{17}\).
Here \(T_7<0.000139\) and \(T_{j+1}/T_j\le(2j+1)(j+1)/(54(j-1))\). This increasing majorant is bounded by \(0.38,0.41,0.45\) for \(j=7,8,9\), then by \(0.6,0.8,1.06\) on \(10\)--\(13\), \(14\)--\(18\), \(19\)--\(25\), respectively. Consequently
\begin{align*}
 \frac{\sum_{j=7}^{26}T_j}{T_7}
 &\le 1+0.38+0.38\cdot0.41\\
 &\quad+0.38\cdot0.41\cdot0.45
 \left[\frac1{0.4}+0.6^4\left(\frac1{0.2}+0.8^5\cdot8\cdot1.06^8\right)\right]\\
 &<1.81 .
\end{align*}

\paragraph{Long walks.}
Group the other leaves by the split separating them from the starting leaf, as in the Green sum in \cite[(4.5)]{Rath}. The \(2^i\) leaves across the split of height \(i+1\) require \(2j\ge n(3/2)^i\). Summing and using \(2<(3/2)^2\) gives at most \(1+8j^2/n^2\) reachable leaves including the starting one. Each has \(n/2\) sites of the right parity.

A bound on each transition is \(\E |s|^{2j}\) by Fourier inversion. To compensate for the factor \(n\) in arbitrarily large dimensions, let \(h=\lfloor d/27\rfloor\). Select \(27h\) coordinates uniformly without replacement. Given the cosines, their selected mean has expectation \(s\). By Jensen we may bound the moment by that of the selected mean. Divide the selected coordinates into \(h\) groups of 27 with independent symmetric means \(Y_1,\ldots,Y_h\). In the expansion of \((\sum_i Y_i)^{2j}\) only words with all multiplicities even survive. There are at most \(h^{2j-1}\) such words since the last letter is forced. Each expectation is at most \(\E |Y_1|^{2j}\) by H\"older. Thus, for \(j\ge27\), symmetry and the single-angle estimate in Section~\ref{sec:field} give
\[
 \E |s|^{2j}\le \frac{\E |Y_1|^{2j}}h
 \le\frac2h\,b(2j/27)^{27}
 \le\frac2h(0.466)^{27}\left(\frac{13.5}j\right)^{13.5},
\]
using \(w^{2j}\le e^{-2j(1-w)}\) for \(0\le w\le1\).
Since \(d\le27h+26\), we have \(n/h\le84800\). Summing \((27/j)^{11.5}\) by integral comparison yields
\begin{align*}
 31\sum_{j\ge27}r_{2j}
 &\le31\cdot84800\cdot(0.466)^{27}2^{-13.5}
 \left(1+\frac{8\cdot27^2}{43200^2}\right)
 \left(1+\frac{27}{10.5}\right)\\
 &<0.00001.
\end{align*}
Together with \(31\cdot1.81\cdot0.000139+0.00001<0.008\) this proves the bound on \(y\).

\paragraph{The norm for bounded \(q\).}
For \(v\ge0\), \(\log^2(1+v)\le2v/3\). Indeed \(e^z-1-1.5z^2\) on \(z\ge0\) has its only possible interior minimum at the larger root of \(e^z=3z\), between \(1\) and \(1.55\) by convexity and the exponential series. Its value there is \(0.5-1.5(z-1)^2>0\). For \(q\le1000\), \(\beta\le2.4\log(1000)/54<0.308\), hence \(t\le1.18\beta\). Applying the inequality to \(b_w\) and summing gives
\[
 u=\frac{\sum_w b_w^2}{JN}
 \le\frac23\left(\frac t\beta+\frac{t^2}J\right)
 \le\frac23\left(1.18+\frac{1.18^2\cdot0.308}{54}\right)<0.8 .
\]

\subsection{A negative rate for every number of colors}

We show \(\mathcal R\le-0.001\) in \eqref{adaptive:rate}. In all cases \(B<q\) and \(0.0075+3/n<0.00757\). The numerical logarithm bounds below can be checked by reducing the argument to \([1,2]\) by powers of two. For \(z\) in that interval put \(v=(z-1)/(z+1)\). The sum \(2\sum_{i=0}^{9}v^{2i+1}/(2i+1)\) underestimates \(\log z\) by at most \(2v^{21}/[21(1-v^2)]\).

First take \(q\le44\). From \(p\le\beta/(1+\beta/2)\), obtained by integrating \(1/(1-z^2)\ge1\) up to \(\beta/2\), we get
\[
 \log\frac{(M-1)p e^{a\beta}}q
 \le \log(J/q)+\frac{-1+(a-1/2)J+J^2/(8M)}M .
\]
Here we used \(\log(1+z)\ge z-z^2/2\) for \(z\ge0\). Since \(m/n\ge0.9999\), \(J^2<8M\) and \(J\le2.835\) for \(q=3\), the logarithmic contribution to \(\mathcal R\) is at most
\[
 0.9999\log(J/q)+
 \begin{cases}-0.50/M & q=3,\\ aJ/(2M) & q\ge4.\end{cases}
\]

Insert this, \eqref{adaptive:loss} and \(x\le F(2.6u/J+0.008)\) from \eqref{adaptive:killed} and \eqref{adaptive:walk}. The upper bound increases with \(J\) at fixed \(u\). Indeed \(JF(2.6u/J+0.008)\) increases by concavity and \(F(0)=0\), \(D/J\) is nonincreasing and \(0.9999/J>u/(2q)\) since \(u\le0.8\). We may therefore substitute \(J=B\), where \(D=1+B/q\). Put
\[
 r'=u/B,\qquad \Lambda=\frac B{q-1}+\frac{\rho(1+B/q)}{aB}.
\]
The last two terms of \eqref{adaptive:loss} after these substitutions are bounded by
\begin{align*}
 \frac{aB}2\big[F(2.6r'+0.008)-\Lambda r'\big]
 &\le \frac{aB}2\left[0.008+
 \left(1-\sqrt{\Lambda/2.6}\right)_+^2\right].
\end{align*}
This uses \(F'\le1\) and maximization of \(F(z)-\Lambda z/2.6\) over \(z\ge0\).

\paragraph{Three to five colors.}
For \(q=3\), \(\Lambda\ge2.38\) and the combined coefficient of \(1/M\) is positive. Hence
\begin{align*}
 \mathcal R
 &\le0.9999\log(B/3)+0.00757+0.001aB\\
 &\quad+\frac{-0.50+0.511B^2/3+(1+B/3)/2}{54}
 +\frac{aB}2\left[0.008+(1-\sqrt{2.38/2.6})^2\right]\\
 &<-0.05655+0.00757+0.00189+0.0342+0.00935<-0.003 .
\end{align*}
For \(4\le q\le44\) we have \(B^2/q\le4\cdot2.4^2/e^2\) by maximizing \((\log q)^2/q\) and checking \(4,5\) directly. Also \(1+B/q\le1.865\). Thus
\[
 0.00757+\frac{0.56B^2/q+(1+B/q)/2}{54}<0.058,
 \qquad 0.001+\frac1{108}<0.0103 .
\]
At \(q=4,5\) use \(\Lambda\ge\Lambda_0=1.74,1.43\), respectively. We get
\[
 \mathcal R\le0.9999\log(B/q)+0.058+0.0103aB
 +\frac{aB}2\left[0.008+(1-\sqrt{\Lambda_0/2.6})^2\right].
\]
The log terms are below \(-0.1449,-0.2527\) and the last terms below \(0.0534,0.1166\), giving rates below \(-0.005,-0.04\), respectively.

\paragraph{Six to forty-four colors.}
The tangent to \(F\) at \(0.38\) gives \(F(2.6r'+0.008)\le0.081+1.37r'\). The coefficient
\(1.37a-B/q-0.82(1/B+1/q)\) is positive at six and increases thereafter. Using \(u\le0.8\) and \(v=\log q\), we get
\begin{align*}
 \mathcal R&\le0.9999(\log B-v)+0.058+0.051aB\\
 &\quad+0.4[1.37a-B/q-0.82(1/B+1/q)] .
\end{align*}
The bound is below \(-0.04\) at both six and seven. Its derivative in \(v\) is
\begin{align*}
 &0.9999(1/v-1)+0.1224[1+(v-1)e^{-v}]\\
 &\qquad+0.4[(2.19+2.4(v-1))e^{-v}+0.82/(2.4v^2)] .
\end{align*}
For \(v\ge\log7\) the first term is below \(-0.485\), the second below \(0.140\) since \((v-1)e^{-v}\le e^{-2}\), and the last decreases from less than \(0.292\). Thus the derivative is negative.

\paragraph{At least forty-five colors.}
Use \(S\ge0\), \(C\le aJx/2\) and \(p\le\beta\). Through \(q=1000\), \(x\le2.6r+0.008\) and \(u\le0.8\). For \(q\ge1000\) use \(x\le F(2.6\cdot0.31+0.008)<0.45\). Consequently
\[
 \mathcal R\le0.9999(\log B-\log q)+0.00757+
 \begin{cases}
 1.04+0.024B & 45\le q\le1000,\\
 0.245B & q\ge1000.
 \end{cases}
\]
Both bounds decrease with \(\log q\) on the stated intervals, since \(B=2.4\log q\). They start below \(-0.32\) and \(-0.028\), respectively.

This proves the claimed rate, so \eqref{adaptive:rate} gives
\[
 \limsup_T\Pr_T(D_{R_k})\le q e^{-0.001n2^k}\le q e^{-0.00025R_k}.
\]
Since \(R_{k+1}/R_k\le8\), monotonicity in the radius gives exponential decay at every radius, adjusting the prefactor for radii below \(n\). The strict bounds in Lemma~\ref{lem:caps} cover all \(0<\beta<\beta_c\) and a right neighborhood of \(\beta_c\). Lemma~\ref{lem:onset} now gives all the stated phase conclusions and exponential critical free decay for \(d\ge27\).

\section{Color components in three dimensions}\label{sec:cuts}

Let \(d=3\) and \(q\ge Q=230\). We prove that for some \(C_q,c_q>0\),
\[
 \phi_p^0(D_r)\le C_q e^{-c_q r}
 \qquad (r\ge1,\ \beta>0,\ \theta\le .001).
\]
We compare the entire component of a color with an independent bond cluster at small \(\beta\). At large \(\beta\) we count its outer boundary. The two estimates meet at
\[
 K=2.46,\qquad \delta=.00015,\qquad
 \beta_0=2a(\log K+\delta).
\]

\subsection{A comparison of exact components}

By FK monotonicity it suffices for \(0<\beta\le\beta_0\) to work at \(\beta_0\). In a finite free box fix a connected set \(A\) of \(N\) sites containing 0. Write \(I\) for its number of internal edges and \(b\) for the number from \(A\) to the rest of the box. The full lattice edge boundary has size \(m=6N-2I\ge b\). Put
\[
 x=e^{\beta_0},\qquad h=1+(x-1)/q,\qquad \tau=x/h .
\]
Let \(E_A\) be the event that \(A\) is exactly the component of color zero containing 0. Since all \(b\) edges mismatch on \(E_A\), its weight is at most \(x^I Z_{\rm out}\), where \(Z_{\rm out}\) is the free partition sum on the induced exterior.

To bound the full partition sum divided by \(q^N Z_{\rm out}\), give the sites of \(A\) independent uniform colors and sample the free exterior independently. Expand the \(I+b\) factors \(1+(x-1)\1_{\{\sigma_u=\sigma_v\}}\). Conditional on the exterior FK bonds, the colors of exterior clusters and of sites in \(A\) are independent uniform. Any \(j\) requested equalities have probability at least \(q^{-j}\), since each merges at most two classes of variables. The ratio is therefore at least \(h^{I+b}\), giving
\[
 \Pp(E_A)\le q^{-N}\tau^I h^{-b}
     =(\tau^3/q)^N\tau^{-m/2}h^{-b}.
\]

\paragraph{Connecting \(A\).}
Use independent bonds of opening probability \(1-s\), with \(s=.480\), and write \(\Pp_s\) for their law. Orient the internal edges towards increasing coordinate sum. If \(k(v)\) is the indegree, the probability that each vertex of positive indegree has an open incoming edge is
\(\prod_{v:k(v)>0}(1-s^{k(v)})\), by disjointness of the groups of edges. On this event select one such open edge uniformly at each of these vertices, independently given the bonds. The selected edges form a forest, since a vertex of maximal coordinate sum on a cycle would have two incoming edges. It has as many trees as there are vertices of indegree zero, say \(l\).

Conditional on the selection, an unselected edge has conditional odds of being open, given all the other bonds, equal to
\[
 \frac{1-s}{s}\frac{j}{j+1},
\]
where \(j\ge1\) other edges in its group are open. Indeed the selection contributes the reciprocal of the open count. Thus its opening probability is at least \((1-s)/(1+s)\), also under partial exposure. Using just the forest, choose \(l-1\) further edges joining its trees, possible since \(A\) is connected. Expose them successively. With
\[
 f(0)=\log\frac{1+s}{1-s},\qquad
 f(k)=-\log(1-s^k)\quad (1\le k\le3),\qquad D=.312 ,
\]
we obtain
\[
 \Pp_s(A\text{ internally connected})
 \ge \exp\Big\{-\sum_{v\in A} f(k(v))\Big\}
 \ge e^{-N f(3)-mD/2}.
\]
We allowed \(l\) joins in the cost and used \(\sum_v(3-k(v))=m/2\). Indeed \(f(k)\le f(3)+(3-k)D\) follows by convexity on \([1,3]\) and the checks at \(0,1\). For \(S=1+s+s^2\) these are \((1+s)S<2.532<e^{3D}\) and \(S<1.711<e^{2D}\).

Closing the \(b\) edges to the exterior gives an additional factor \(s^b\) for \(A\) to be the exact origin bond cluster \(\mathcal C(0)\). Hence
\[
 \frac{\Pp(E_A)}{\Pp_s(\mathcal C(0)=A)}
 \le
 \left(\frac{\tau^3}{q(1-s^3)}\right)^N
 \left(\frac{e^D}{\tau}\right)^{(m-b)/2}
 \left(\frac{e^D}{s^2 x h}\right)^{b/2}.
\]

\paragraph{Checking the constants.}
Write \(B=K^2e^{2\delta}\), so \(x=B^{1-1/q}\). Both \(x\) and \(\tau\) increase with \(q\), and \(\tau^3/q\) decreases on \(q\ge Q\), since
\[
 0<q^2\frac{d}{dq}\log\tau
 =\left(1-\frac{x}{qh}\right)\log B+\frac{x-1}{h}
 \le\log B+B-1<7 .
\]
At \(q=Q\), \(6.0059<x<6.0065\), whence
\[
 5<\tau<5.880,\qquad e^D<1.367<s^2 x,\qquad
 5.880^3<204<Q(1-s^3).
\]
For instance, \(.9001<\log K<.9002\) follows by comparing \(K\) to the exponentials of the endpoints. Use \(x=K^2e^{-y}\) with \(y=(2\log K+2\delta)/Q-2\delta\) and \(1-y\le e^{-y}\le1-y+y^2/2\). For the positive exponential checks up to argument one, the Taylor polynomial through degree eight has error below \(.00001\).

Thus the last two factors in the comparison are at most one. An open arm requires a component of one color with \(N\ge r+1\). Summing over exact origin clusters, which are disjoint events under \(\Pp_s\), and over colors, then passing to infinite free volume at fixed radius, gives
\[
 \phi_p^0(D_r)\le q\left(\frac{\tau^3}{q(1-s^3)}\right)^{r+1}
 \qquad(0<\beta\le\beta_0).
\]

\subsection{The cost and number of oriented cuts}

Fix \(\beta\ge\beta_0\) and take any subsequential local limit of the joint laws on even tori. Such limits exist by compactness. Call a set of oriented edges compatible with \(X\) if \(X=1\) at each tail and \(X=0\) at each head. For any fixed set \(S\) of \(n\) distinct underlying edges with prescribed orientations,
\[
 \Pp(S\text{ compatible with }X)\le e^{-\beta n/(2a)}
 \le K^{-n}e^{-\delta n}.
\]
Indeed, on each sufficiently large torus put \(b=\sum_{(u,v)\in S}(\delta_u-\delta_v)\). Then
\[
 |\langle b,F\rangle|^2\le n\sum_{\{u,v\}}(F_u-F_v)^2
 =6n\langle F,(I-P_T)F\rangle .
\]
Testing on \(F=(I-P_T)^{-1}_0 b\) bounds the inverse quadratic form by \(6n\). The zero-sum field \(\beta b/a\) thus has log moment at most \(\beta n/(2a)\) by Section~\ref{sec:field}, while \(\langle b,X\rangle=n\) on the event. The bound follows before passage to the limit and applies jointly to edge-disjoint sets even with shared vertices.

A cut consists of all edges between two nonempty connected complementary sets in \(\Z^3\), directed from the side labeled 1 to the side labeled 0. These labels specify the geometry. Compatibility imposes spin conditions only at the endpoints of cut edges.

For counts of completed surfaces, compare Balister and Bollob\'as \cite[proof of Theorem~6]{Surfaces} on primitive contours through a fixed face and Bonati \cite[(21)]{Bonati} on three-dimensional Ising surfaces. Here we need a bound for partial explorations. In particular the exploration can stop upon reaching a given size without assuming the entire cut is finite.

\begin{lemma}\label{cuts:count}
Fix an oriented root edge and \(m\ge1\). There is a finite family of sets \(S\) of oriented edges, each of size at least \(m\), with
\[
 \sum_S K^{-|S|}\le1,
\]
such that every cut through the root of size at least \(m\), including every infinite one, contains a member. In particular there are at most \(K^m\) such cuts of size exactly \(m\).
\end{lemma}

\begin{proof}
Follow a cut by revealing side labels and marking some of its edges with their orientations. Whenever all vertices of a unit square are labeled, mark all its crossing edges. Fix all choices of positions and directions by deterministic orders on the available information. We can restrict to histories consistent with some cut. Write \(w=1/K\) and give each alternative at a step weight \(w\) to the power of the number of new marks. We will add at least one mark per step with sum of weights at most one. Start by marking the root, labeling its endpoints and completing a fixed incident square. The four assignments give total weight at most \(w(3w+w^3)<1\).

Use the signed sum around a square, counting marks along the traversal as \(+1\), against it as \(-1\), and all other edges as zero. Call a square balanced if this sum vanishes. If every square is balanced, the marks give a gradient, since every finite closed walk reduces by commuting coordinate steps and canceling backtracks. Its potential is constant on each of the two connected sides and jumps across the root. Thus the entire cut is marked.

Otherwise choose an unbalanced square \(B\) and a mark \(e\) on it. We maintain the following property for each mark. Either it lies on a fully labeled square, or three of its four incident squares each have just two marks meeting at the same endpoint of the given mark, with the fourth vertex unlabeled. Each of these three squares is balanced, and any further mark there makes the square fully labeled. This property holds after initialization.

We can arrange that either a fully labeled square \(F\) through \(e\) is perpendicular to \(B\), or both perpendicular squares are balanced with exactly two marks meeting at a vertex and one unknown label each. Indeed, if a fully labeled square through \(e\) is coplanar with \(B\), we can switch \(B\) to any unbalanced perpendicular square and use the former as \(F\). If there is no fully labeled square through \(e\), only one incident square can be unbalanced. In either case a balanced square containing \(e\) with a vertex unlabeled must have one other mark adjacent to \(e\), since opposite marks label all four vertices.

Write \(f_1,f_2\) for the endpoints of \(e\), labeled \(0,1\) respectively, and \(g_1,g_2\) for their neighbors across \(B\). We use vertex names also for their labels. At least one \(g_i\) is unknown. If just one is known, say \(g_i\), and \(g_i=f_i\), revealing the other costs at most \(2w\) since its labeled neighbors differ. If \(g_i\ne f_i\), the crossing \(f_i g_i\) is unmarked, as its mark would balance \(B\). Complete a perpendicular square through this crossing. Besides \(w\) for the crossing, the two remaining vertices cost at most \(3w+w^3\) if both are unknown, or \(1+w^2\) or \(2w\) if one is unknown, counting the two edges incident to that vertex. Each product is below one.

\paragraph{Both labels unknown with a fully labeled perpendicular square.}
Complete the cube spanned by \(B,F\). Number the vertices of \(F\) cyclically as \(f_1,\ldots,f_4\) and their translates on the opposite face as \(g_1,\ldots,g_4\). Count only disagreements with at least one newly revealed endpoint. There is always a new mark on \(B\).

If just \(g_1,g_2\) are unknown, the two constant pairs contribute at most \(w+w^3\). Each disagrees once with \(F\) and together they have two disagreements with \(g_3,g_4\), giving \(w^{1+j}+w^{3-j}\) for \(0\le j\le2\). The two nonconstant pairs contribute at most \(w+w^3\) as well, using only their mutual disagreement and their distance from the labels on \(F\).

With three unknowns, complement labels if needed so the fixed opposite label is 0. The three positions on \(F\) facing the unknowns contain \(h=1\) or \(2\) ones, since \(f_1\ne f_2\). The two constant assignments on the unknowns give \(w^h+w^{5-h}\), and every other assignment changes at least twice around the opposite face. Summing the weights from disagreements with \(F\) gives the bound
\[
 w^h+w^{5-h}+w^2\big[(1+w)^3-w^h-w^{3-h}\big].
\]
With four unknowns, each opposite face contributes \(w\) raised to its number of changes around the face plus its Hamming distance to \(F\). The two constant strings have zero changes, the eight with one or three ones and the four adjacent pairs have two changes, and the two alternating strings have four. Summing by overlap with the ones on \(F\) gives, up to symmetry,
\[
\begin{array}{ll}
 \text{ones on }F & \text{weight bound}\\
 \text{singleton} & w+w^2+3w^3+6w^4+3w^5+w^6+w^7\\
 \text{adjacent pair} & 3w^2+4w^3+2w^4+4w^5+3w^6\\
 \text{opposite pair} & 2w^2+4w^3+5w^4+4w^5+w^8 .
\end{array}
\]
The bounds for two, three and four unknowns are respectively below \(.959,.814,.997\) even at \(w=.41\).

\paragraph{Both labels unknown with two balanced perpendicular squares.}
Each of the two unit vectors \(u\) normal to \(B\) gives a perpendicular square through \(e\). Assign it to endpoint \(i\) if \(h=f_i+u\) has label opposite to \(f_i\) and \(f_i h\) is marked. Exactly one endpoint qualifies. Put \(t=g_i+u\), and call \(g_i\ne f_i\) a turn at \(i\).

Revealing \(g_1,g_2\) costs \(w\) on \(B\) for no turn or for either single turn, and \(w^3\) for two turns. For each \(u\) use the following additional factors from the square \(f_i,h,t,g_i\).
\begin{itemize}
 \item If \(t\) is unknown or has the label of \(h\), use factors \((2w,1)\) for no turn and a turn at \(i\), respectively. On no turn complete the square, since \(h\) and \(g_i\) differ. If \(t\) was known, \(g_i t\) alone contributes \(w\). On a turn no further reveal is needed.
 \item If \(t\) is known with the label of \(f_i\), use \((1,w)\). On a turn the edge \(g_i t\) is newly marked. The edge \(ht\) may have been marked earlier.
\end{itemize}
The extra edges and possible new vertices \(t\) are distinct for the two directions, so the factors multiply for each fixed pair of turns. If one pair of factors is \((1,w)\), summing over the four assignments gives the bounds
\[
\begin{array}{c|cc}
 & \text{other factors }(2w,1) & \text{other factors }(1,w)\\ \hline
 \text{same endpoint} & 4w^2+w^2+w^4 & 2w+w^2(w+w^3)\\
 \text{distinct endpoints} & w+2w^2+2w^3+w^4 & w+2w^2+w^5 .
\end{array}
\]
All are below one at \(w=.41\). If both pairs are \((2w,1)\) and the endpoints differ, the sum is at most \(4w^2+5w^3<1\), since \(K^3=14.886936>4K+5=14.84\).

If both pairs are \((2w,1)\) at the same endpoint \(i\), reveal \(g_i\) first. On no turn reveal the other vertex and complete both side squares, costing at most \(2w(2w)^2\). On a turn mark \(f_i g_i\) and end the step immediately, costing at most \(w\). This new mark lies in three squares with adjacent marks at \(f_i\), namely \(B\) and both side squares. Unless one is fully labeled, they are balanced with their fourth vertices unknown. This preserves the required property, since every other new mark lies in a fully labeled square. The total is at most \(w+8w^3<1\).

Stop each branch at the first completed step with at least \(m\) marks, discarding branches that terminate earlier with fewer. The tree is finite and replacing a node by its children never increases total weight. Thus the surviving sets have total weight at most one, including those that overshoot \(m\). Every cut of size at least \(m\) follows a surviving branch, and for size exactly \(m\) its marks give the whole cut.
\end{proof}

At a fixed directed root, the probability that some stopped set in Lemma~\ref{cuts:count} is compatible with \(X\) is at most \(\sum_S K^{-|S|}e^{-\delta |S|}\le e^{-\delta m}\). An infinite compatible cut through the root requires this event for every \(m\). Taking \(m\) to infinity and then a countable union over roots excludes every infinite compatible cut almost surely. For \(k\) given roots, the probability of edge-disjoint compatible cuts of size \(m\), one through each root, is at most \(e^{-\delta mk}\). Indeed sum only over edge-disjoint tuples of complete cuts and use the field bound on their union.

\subsection{Excluding infinite color components}

Suppose \(\theta\le .001\). Let \(Q_L=[-L,L]^3\cap\Z^3\), \(V=|Q_L|\), and \(\rho=.006\). In the chosen torus limit, with probability tending to one as \(L\to\infty\), at most \(\rho V\) sites of \(Q_L\) have \(X=1\). Indeed \(\mu=1/q+a\theta\le .001+.999/Q<\rho\). Optimizing a positive constant field on \(Q_L\) in Section~\ref{sec:field} gives upper tail at most
\[
 \exp\left\{-\frac{J(\rho-\mu)^2 V^2}{2a\langle\1_{Q_L},G\1_{Q_L}\rangle}\right\}.
\]
The quadratic form is \(o(V^2)\) since \(G(0,x)\to0\) at infinity by integrability of its Fourier transform.

If \(U\) is an infinite component of \(X=1\), each component \(W\) of its complement has a compatible cut directed into \(W\). All edges entering \(W\) come from \(U\) and have heads with \(X=0\) by maximality. The other side is connected because every other complementary component touches \(U\). Almost surely each \(W\) is finite, since the connected exterior of a cube containing all cut edges lies on a single side. We show that these finite holes and \(U\) cannot cover \(Q_L\).

For any finite nonempty set of volume \(v\) and edge boundary size \(m\),
\[
 v\le (m/6)^{3/2}\le m^2 .
\]
Indeed each coordinate projection obtained by dropping one coordinate counts lines contributing at least two boundary edges each. The product of the three projection sizes is at least \(v^2\). For a uniform site in the set, expand the three projection entropies by the chain rule in coordinate order. Conditioning on all earlier coordinates can only decrease each term, leaving twice the joint entropy \(\log v\). Each projection entropy is at most the log of its support size. The claimed bound follows by the arithmetic-geometric mean inequality.

\paragraph{Small holes.}
Put \(m_0=300000\) and \(Q'=Q_{L+m_0^2+2}\). A hole meeting \(Q_L\) with \(m<m_0\) has its boundary in \(Q'\) by connectedness and the volume bound. Its volume is at most \((m/6)\sqrt{m_0/6}<224m/6\). Let \(R\) be the inner vertex boundary of \(Q'\). Every component of \(U\cap Q'\) meets \(R\), since \(U\) is connected and infinite. Thus \(U\cap Q'\) has at least \(|U\cap Q'|-|R|\) internal edges. Subtracting twice this count from \(6|U\cap Q'|\) leaves at most \(4|U\cap Q'|+2|R|\) edges available to the disjoint hole boundaries. Applying the density estimate to \(Q'\), with probability tending to one the volume of these holes together with \(|U\cap Q_L|\) is at most
\[
 \rho(1+224\cdot 4/6)V+o(V)<.91V
\]
for every candidate \(U\), since \(|Q'|/V\to1\) and \(|R|=o(V)\).

\paragraph{Large holes.}
Fix \(\gamma=3/4\). For \(m\ge m_0\) set \(k=\lceil V e^{-\gamma\delta m}\rceil\). Consider the holes of a single \(U\) with boundary size \(m\) and at least one boundary edge incident to \(Q_L\). If there are \(k\) such holes, we can choose \(k\) distinct directed roots among at most \(12V\) possibilities. The probability that this happens for any \(U\) is at most
\[
 \binom{12V}{k}e^{-\delta mk}
 \le \big[12e\,e^{-(1-\gamma)\delta m}\big]^k
\]
by the joint cut bound, with one cut assigned to each chosen root. The base is summable in \(m\) and at most \(12e\,e^{-11.25}<.001\). For each fixed \(m\) the power tends to zero. By dominated convergence, with probability tending to one every such count is strictly below \(Ve^{-\gamma\delta m}\), simultaneously for all \(m\) and \(U\). These holes then have total volume for each \(U\) at most
\[
 V\sum_{m\ge m_0}(m/6)^{3/2}e^{-\gamma\delta m}<.001V .
\]
The first term of the series is \(50000^{3/2}e^{-33.75}<3\cdot10^{-8}\) and the successive ratio is at most \(\exp(1.5/m_0-\gamma\delta)<e^{-.000107}\).

A hole meeting \(Q_L\) with no boundary edge incident to it contains \(Q_L\) by connectivity. Then \(m\ge\sqrt V\), and following the positive first coordinate axis from 0 gives a boundary edge within \(v\le m^2\) steps. Allowing both orientations, the probability of any such hole is bounded by
\[
 \sum_{m\ge\sqrt V}2(m^2+1)e^{-\delta m}=o(1).
\]
These estimates hold without conditioning on \(U\). With probability tending to one the proposed covering falls short of \(V\), so almost surely no infinite component of color zero exists.

\subsection{From the outer cut to the radius}

Fill the finite complementary components of the color-zero component containing 0, when present. The resulting set is finite and connected with connected complement, since the exterior of a sufficiently large cube is connected. Its cut is compatible with \(X\), directed outwards, since every edge to the infinite complement leaves the original component. If that component reaches graph distance \(r\), it spans at least \(r/3\) in some coordinate. Every intervening coordinate value occurs and supplies a distinct nonempty line in a fixed transverse direction. Thus the cut size satisfies \(m\ge2r/3\). The filled volume is at most \(m^2\), giving the same axis bound on the location of a root.

Each open arm lies in one color component. Summing over colors once and using domination of the free law by the torus limit for the local increasing event \(D_r\) gives
\[
 \phi_p^0(D_r)\le q\sum_{m\ge 2r/3}2(m^2+1)e^{-\delta m}
 \qquad(\beta\ge\beta_0,\ \theta\le .001).
\]
Together the two ranges give the claimed uniform exponential bound. Lemma~\ref{lem:onset} now gives the critical free bound, finite free susceptibility, the magnetization jump and the strict pressure derivative gap.

\section{Shortest paths of one color}\label{sec:induced}

An open crossing gives a crossing of one color. We may therefore minimize
the length over all paths of that color, even those using closed edges.
If two distant parts of the resulting path come within two lattice steps
of each other, every vertex that would complete a shortcut must have a
different color. We use these vertices as a killing set for the walk in
the field bound.

\begin{theorem}\label{induced:criterion}
Let \(4\le d\le39\) and \(q\ge3\) be integers. Suppose some integer
\(n\ge5\) satisfies
\[
 H g < 0.999^2\log q
\]
with \(g,H\) given by \eqref{induced:g} and \eqref{induced:H} below.
Then \(\theta(p_c)\ge0.001\), the critical free susceptibility is finite,
and \(\mathcal P'_+(\beta_c)>\mathcal P'_-(\beta_c)\).
Moreover \(\phi^0_{p_c}(D_r)\le C e^{-cr}\) for some \(c,C>0\).
\end{theorem}

\subsection{Grounding the potential on the excluded set}

Let \(A,B\) be disjoint finite sets, \(N=|A|>0\), and put
\(u=\1_A\). Write \(G^B\) for the walk Green function counting visits
strictly before the first hit of \(B\), with zero rows and columns on
\(B\). We first prove that whenever \(\beta>0\), \(\theta\le0.001\) and
\(\langle u,G^B u\rangle\le gN\),
\begin{equation}\label{induced:field}
 \limsup_T\Pr_T(X|_A=1,\ X|_B=0)
 \le \exp\!\left(-N\,\frac{0.999^2\log q}{g}\right).
\end{equation}
The sets and the fields used below are fixed before taking the torus limit.

Sum the first hitting distributions on \(B\) over starting points in \(A\)
to obtain a measure \(\nu\) of mass at most \(N\), omitting walks that
never hit. Set \(f=u-\nu\). Splitting at the first hit, as in
\cite[(1.5)--(1.6)]{DR} with the walk killed outside \(B^c\), and using symmetry gives
\[
 Gf=G^B u,\qquad
 \langle f,Gf\rangle=\langle u,G^B u\rangle,\qquad
 \langle f,u\rangle=N.
\]
The initial visits give \(g\ge1\). Put \(z=0.999/g\). On the event in
\eqref{induced:field},
\[
 \langle f,X-1/q-a\theta\rangle
 =aN+\nu(B)/q-a\theta(N-\nu(B))\ge0.999aN .
\]
The field \(Jzf\) has nonnegative sum. The Gaussian bound of
Section~\ref{sec:field} and Markov's inequality thus give a first upper
bound \(\exp[-(aJN/2)\,0.999^2/g]\).

For a second bound put \(D=I-P\), \(v=J(zf-Du)\), so
\(0\le\sum_x v_x\le JzN\). Let \(m\) count edges internal to \(A\)
and put \(\psi=\1_{A^c}Pu\). Condition on the exterior spins. On exteriors
with \(X|_B=0\), the conditional probability of the event has numerator
\(\exp(\beta m+J\langle \psi,X\rangle)\), counting only edges incident
to \(A\). With the same denominator, the conditional expectation of
\(\exp\langle v,X-1/q\rangle\) has numerator at least
\[
 q^N\exp\!\left(\frac{\beta m}{q}+J\langle \psi,X\rangle
                        +\frac{Jz\nu(B)}q\right).
\]
Indeed, insert independent uniform colors on \(A\) and apply Jensen.
The interior field averages to zero and every incident edge matches with
probability \(1/q\). The contribution \(J\sum_x \psi_x/q\) from edges
leaving \(A\) cancels the centering of \(J\psi\). The remaining
exterior term \(-Jz\nu\) contributes \(Jz\nu(B)/q\) to the exponent.
Thus the conditional expectation is at least \(q^N e^{-a\beta m}\)
times the conditional probability, also on the remaining exteriors
where that probability vanishes.

Write \(i=\langle u,Pu\rangle/N\), so \(\beta m=JiN/2\).
Since \(GD=DG=I\) in finite-support pairings by telescoping,
\[
 \frac{\langle v,Gv\rangle}{J^2N}\le z^2g-2z+1-i.
\]
Average the conditional comparison and apply the Gaussian bound to \(v\).
The log of our second upper bound divided by \(N\) is at most
\[
 -\log q+\frac{aJ}{2}\bigl(i+2\theta z+z^2g-2z+1-i\bigr)
 \le -\log q+\frac{aJ}{2}\left(1-\frac{0.999^2}{g}\right).
\]
This bound increases in \(J\), while the first decreases. They agree
at \(aJ/2=\log q\), proving \eqref{induced:field}.

\subsection{Walk bounds at short and long distances}

For \(1\le k\le4\) let \(h_k=\max_{|x|_1\ge k}G(x,0)\).
The maximum occurs at a vector with \(k\) ones and all other coordinates
zero. Indeed first entrance reduces the bound to the sphere of radius
\(k\), and signs do not matter. For any two axes, condition on the
times the walk uses either axis and on the other steps, leaving the
choice within the pair unobserved. The sum and difference of the two
coordinates are then independent simple walks of the same length.
Transferring a unit from the larger coordinate to the smaller when they
differ by at least two preserves their sum and cannot decrease the
binomial mass of the difference. Repeating this proves the assertion.
In particular \(G(0,0)=1+h_1\) by recursion.

Put \(m_0=\max(40,2d)\), \(\delta=k\bmod 2\), and
\[
 F(X)=\sum_{i=0}^{m_0}\frac{X^i}{(i!)^2},\qquad
 L(X)=\sum_{i=0}^{m_0}\frac{X^i}{i!(i+1)!}.
\]
We use \(h_k\le U_k\), where
\begin{equation}\label{eq:walksum}
 \begin{split}
 U_k={}&\sum_{j=\lceil k/2\rceil}^{m_0-1}
 \frac{(2j-\delta)!}{M^{2j-\delta}}\,
 [X^{j-\lceil k/2\rceil}]\,L(X)^k F(X)^{d-k}\\
 &+2(0.415)^d(d/2)^{d/2}\,
       \frac{(m_0-1/2)^{1-d/2}}{d/2-1}.
 \end{split}
\end{equation}
At time \(2j-\delta\) the walk needs \(j-\lceil k/2\rceil\) negative
steps in total. Counting their allocations and the corresponding positive
steps gives the coefficient above. For the omitted times, replace pairs
of ones by zeros. This can only increase the mass by the same two-axis
comparison, now changing the sum from two to zero. The resulting
probability is \(P^{2j}(0,0)\) in either parity, since
\(P^{2j-1}(0,e_1)=P^{2j}(0,0)\).
For independent uniform angles \(t_i\) and \(s=d^{-1}\sum_i\cos t_i\),
Fourier inversion and symmetry give, for \(j\ge m_0\),
\[
 P^{2j}(0,0)=\E s^{2j}\le2\E e^{-2j(1-s)}
 =2 b(2j/d)^d\le 2(0.415)^d(d/2)^{d/2}j^{-d/2}.
\]
Here \(2j/d\ge4\), so Section~\ref{sec:field} applies.
Integrating the convex power on unit intervals centered at \(j\)
gives the stated tail. Section~\ref{sec:numbers} gives \(h_1<0.31\)
for \(d=4\) and \(h_1<0.2\) for \(5\le d\le39\). In particular
at \(d=5\) it gives \(U_1<0.160\) and \(U_3<0.024\).

For use at larger distances set
\[
 (\ell,K,w)=
 \begin{cases}
 (2,1.3,6d)&d=4,\\
 (3,3.2,3d)&5\le d\le39.
 \end{cases}
\]
Here \(w\) will set the gaps in the construction below. We claim
\[
 G(x,0)\le K r^{-\ell},\qquad r=|x|_1\ge4d .
\]
Let \(Y_t\) start at zero and perform the walk at rate \(d\), so that
\(G(x,0)=d\int_0^\infty \Pp(Y_t=x)\,dt\).
Tilt by \(\lambda\) times the coordinate signs of \(x\), choosing either
sign for a zero coordinate. Fourier inversion gives
\[
 \Pp(Y_t=x)\le e^{-\lambda r+dt(\cosh\lambda-1)}
                   b(t\cosh\lambda)^d.
\]
Indeed the tilted transform in each coordinate has modulus
\(\exp[t(\cosh\lambda\cos u-1)]\) at angle \(u\), giving the bound
by integration. For \(0\le\lambda\le1\),
\(\cosh\lambda-1\le0.544\lambda^2\) by the series, and
\(b(t\cosh\lambda)\le b(t)\). Up to \(t=r/d\), use \(\lambda=1\).
Since \(b(t)^d=\Pp(Y_t=0)\), this part costs at most
\((1+h_1)e^{-0.456r}\).
For \(t\ge r/d\ge4\), use \(\lambda=r/(dt)\).
With \(s=1+\ell/2\le d/2\), the remaining contribution is at most
\[
 d(0.415)^d\int_0^\infty t^{-s}e^{-0.456r^2/(dt)}\,dt
 =\frac{d^s(0.415)^d\Gamma(s-1)}{0.456^{s-1}r^\ell}.
\]
The factor \(r^\ell e^{-0.456r}\) decreases on the required range.
For \(d\ge5\) the late coefficient decreases with \(d\), by the ratio
bound \(0.415(6/5)^{5/2}<1\). Using \(r\ge20\) for \(d\ge5\)
and \(r\ge16\) for \(d=4\), respectively, gives
\begin{align*}
 r^3G(x,0)&\le 1.2\cdot20^3e^{-9.12}
    +\frac{5^{5/2}(0.415)^5\Gamma(3/2)}{0.456^{3/2}}
    <1.06+2.01<3.2,\\
 r^2G(x,0)&\le 1.31\cdot16^2 e^{-7.296}
    +\frac{16(0.415)^4}{0.456}
    <0.242+1.043<1.3.
\end{align*}
Summing through degree nine gives \(e^3>20.05\). We also have
\(e^{0.12}>1.127\) and \(e^{7.296}>20^2\sum_{i=0}^3 1.29^i/i!>1390\).
The first gamma term uses \(\Gamma(3/2)=\sqrt{\pi}/2<0.887\),
\(5^{5/2}<56\), \(0.415^5<0.01232\) and \(0.456^{3/2}>0.307\).

\subsection{Extracting the prescribed and excluded sites}

Fix \(n\ge5\) and take
\[
 R_0=n-1,\qquad R_1=2R_0+4d,\qquad
 R_{j+1}=2R_j+\lceil w\,(1.98)^j\rceil\quad(j\ge1).
\]
On \(D_{R_k}\) choose a shortest monochromatic path from the origin to
the sphere of radius \(R_k\) in the ball. Such a path exists by
Edwards--Sokal. At fixed \(k\) we take the torus large enough that the
ball and its one-step enlargement lift to the lattice. This path is
simple and induced, since a loop or an edge between nonconsecutive
vertices would shorten it.

Starting with the full path at height \(k\), split each segment at
height \(j+1\) with endpoints \(x,y\) at distance \(R_{j+1}\).
From each end follow the segment towards the other, stopping at first
distance \(R_j\) from the starting point. The resulting segments of
height \(j\) lie in balls separated by at least \(R_{j+1}-2R_j>0\).
Keep the first \(n\) vertices of each height-zero segment in its own
orientation, possible since \(R_0=n-1\). These \(2^k\) leaves give
a set \(A\) of \(N=n2^k\) sites.

For each pair in a leaf more than two path steps apart but at lattice
distance two, add all their common neighbors to \(B\). At least one
endpoint is strictly inside the original ball, so every such neighbor
lies in the ball. If it had the root color, the two-step shortcut would
give a shorter monochromatic walk, which we could truncate upon first
hitting the sphere and simplify by erasing loops. Thus \(B\) is disjoint
from \(A\) and excludes the root color. The leaves determine \(B\)
without any further choices.

\subsection{The Green function on the leaves}

Consider one such pair \(x,y\) at distance two and let \(t\) be its
number of common neighbors, one for an axial displacement and two
otherwise. A walk from \(x\) to \(y\) avoiding \(B\) cannot use any
of those neighbors just after \(x\) or just before \(y\). The two-step
contribution vanishes. For longer walks, sum over the first step \(e\)
and reversed last step \(e'\), using the unrestricted
\(G(x+e,y+e')/M^2\) for each choice. Of the \((M-t)^2\) choices left
by the common-neighbor restriction, each step on the support of \(y-x\)
points outwards. Consequently \(|y-x+e'-e|_1=4\) except when
\(e=e'\) off that support. These \(M-2t\) exceptions preserve the
original displacement.

At an axial displacement of length two, one neighbor has distance one
and \(M-1\) have distance three. By recursion the unrestricted entries
of the two types are thus bounded by \(V_1,V_2\), respectively. Summing
over the choices above gives a bound \(E\) for the killed entries that
also covers all lattice distances at least four. Explicitly, put
\[
 V_1=\frac{U_1+(M-1)U_3}{M},\qquad V_2=U_2,
\]
\[
 E=\max\left\{U_4,\ \max_{t=1,2}
 \frac{\big((M-t)^2-M+2t\big)U_4+(M-2t)V_t}{M^2}\right\}.
\]
By parity, \(E\) covers every even path separation at least four.
Odd separations at least three cost at most \(U_3\) by inducedness.
For offsets one and two we use \(U_1,U_2\), respectively, and for the
diagonal \(1+U_1\). The average counts per site for offsets one, two,
odd at least three and even at least four are
\[
 a_1=2-\frac2n,\qquad a_2=2-\frac4n,\qquad
 a_3=\frac{2\lfloor n^2/4\rfloor}{n}-a_1,\qquad
 a_4=n-1-a_1-a_2-a_3 .
\]
Indeed, the two parity classes contribute \(2\lfloor n^2/4\rfloor\)
ordered pairs of opposite parity.

For two leaves from the same height-one split, the vertices of indices
\(i,j\in\{0,\ldots,n-1\}\) have distance at least \(R_1-i-j\ge4d\).
Bound \((R_1-i-j)^{-\ell}\) by the chord in each variable in turn.
Averaging over the two indices gives weight \(1/4\) to each corner of
the square. At each higher split of height \(j+1\), a given site faces
\(n2^j\) sites in the other child, all at distance at least
\(w(1.98)^j\ge4d\) for \(j\ge1\). Summing with \(\rho=2/(1.98)^\ell\)
gives \(\langle u,G^B u\rangle/N\le g\), where
\begin{equation}\label{induced:g}
 \begin{split}
 g={}&1+(1+a_1)U_1+a_2 U_2+a_3 U_3+a_4 E\\
 &+K n\left\{\frac{(4d)^{-\ell}+2(4d+n-1)^{-\ell}+R_1^{-\ell}}4
      +\frac{\rho}{(1-\rho)w^\ell}\right\}.
 \end{split}
\end{equation}

\subsection{Counting the descriptions}

For each leaf count step sequences excluding immediate reversals and
three consecutive sides of a square, both forbidden by inducedness.
Their numbers \(T_l\) for \(l\) steps satisfy
\[
 T_1=M,\qquad T_2=M(M-1),\qquad
 T_{l+1}=(M-2)T_l+T_{l-1}\quad(l\ge2).
\]
There are \(M-2\) continuations after a turn and one extra after a
straight pair. Exactly \(T_{l-1}\) words end in a straight pair, by
repeating the last step. Put
\(\lambda=((M-2)+\sqrt{(M-2)^2+4})/2\).
Since \(T_1\le T_2/\lambda\), the recurrence gives
\(T_{n-1}\le M(M-1)\lambda^{n-3}\).

Each split requires only the displacement from the known starting point
to the other endpoint, since these two sites start the children.
For \(R=R_{j+1}\), signs and weak compositions bound the sphere size by
\[
 2^d\binom{R+d-1}{d-1}
 =\frac{2^d}{(d-1)!}\prod_{i=1}^{d-1}(R+i)
 \le\frac{2^d(R+d/2)^{d-1}}{(d-1)!}.
\]
There are \(2^{k-j-1}\) such splits. After division by the number of
leaves, the log bounds thus have weights \(2^{-j-1}\), which we may
extend to all \(j\ge0\) since the bounds are nonnegative.
As \(\lceil w(1.98)^j\rceil\le w2^j\) for \(j\ge1\), we have
\(R_{j+1}\le2^j(R_1+wj)\). The weighted means of \(j\) and \(2^{-j}\)
are \(1\) and \(2/3\). Factoring out \(2^j\) and applying Jensen gives
\[
 \sum_{j\ge0}2^{-j-1}\log(R_{j+1}+d/2)
 \le\log 2+\log(R_1+w+d/3).
\]
The log of the number of descriptions divided by \(N\) is therefore
at most
\begin{equation}\label{induced:H}
 \begin{split}
 H=\frac1n\big[&\log(M(M-1))+(n-3)\log\lambda+d\log 2\\
               &-\log((d-1)!)+(d-1)\log\big(2(R_1+w+d/3)\big)\big].
 \end{split}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{induced:criterion}]
Put \(\epsilon=0.999^2(\log q)/g-H>0\). For fixed \(k\), apply
\eqref{induced:field} to each realizable description with root color
zero. Taking the finite union and allowing all root colors gives,
for every fixed \(\beta>0\) with \(\theta\le0.001\),
\[
 \limsup_T\Pr_T(D_{R_k})\le q\exp(-\epsilon n2^k).
\]
The actual gaps give
\[
 \frac{R_k}{2^k}\le\frac{R_1}{2}
     +\sum_{j\ge1}\frac{w(1.98)^j+1}{2^{j+1}}=:C_0<\infty.
\]
For \(R_k\le r<R_{k+1}\) use \(D_r\subseteq D_{R_k}\) and
\(2^k\ge r/(2C_0)\). Enlarging the prefactor for \(r<R_0\) gives
a uniform exponential bound in \(r\). Lemma~\ref{lem:onset} now yields
all the conclusions.
\end{proof}

\subsection{Averaging the separations in dimension four}\label{sec:four}
For \(d=4\) take \(n=14\), so \(R_0=13,R_1=42,w=24\). Appendix~\ref{sec:numbers} gives \(H<2.837\) and \(g<2.4472\). We improve the bounds in \eqref{induced:H} and \eqref{induced:g} for this same choice of leaves.

First, the exact sphere size for integral \(R\ge42\) is
\[
 \sum_{i=1}^4 2^i\binom4i\binom{R-1}{i-1}
 =\tfrac83(R^3+2R)\le\tfrac83(R+0.02)^3.
\]
After removing \(2^j\) in the radius estimate we may thus use \(42.02+24j\). Under the weights \(2^{-j-1}\) the conditional mean of \(j\) given \(j\ge2\) is three. Applying Jensen separately at \(0,1\) and on this tail replaces \(42+24+4/3\) by at most
\[
 (42.02^2\cdot66.02\cdot114.02)^{1/4}<61.
\]
The saving exceeds \((3/14)\log((202/3)/61)>0.021\), giving \(H'<2.816\).

At the first split, take chords separately on the index intervals \([0,6]\) and \([7,13]\) in each variable. Each interval has seven integers with mean at the midpoint. The average of \((42-i-j)^{-2}\) is thus at most its average over \(i,j\in\{0,6,7,13\}\), less than \(0.00143\). The original chord bound exceeds \(0.00171\).

At a split of height \(j+1\), \(j\ge1\), half the sites of a child lie within \(R_{j-1}\) of its starting point, since one grandchild starts there. Also \(R_j-R_{j-1}\ge29\cdot2^{j-1}\), since the first difference is 29 and increasing gaps make successive differences at least double. This difference is at least \(0.6\cdot24(1.98)^j\). In units of \(24(1.98)^j\), the lower bounds on distances across the split are therefore \(1,1.6,2.2\) in proportions \(1/4,1/2,1/4\). We need only the average over pairs. The higher-split term in \eqref{induced:g} decreases by a factor at most
\[
 (1+2/1.6^2+1/2.2^2)/4<1/2.
\]
Its original contribution inside the braces was \(2/[(1.98^2-2)24^2]>0.00180\). The saving in \(g\) exceeds
\(1.3\cdot14(0.00171-0.00143+0.00090)>0.0214\), so \(g'<2.426\).
Since \(2.816\cdot2.426<0.999^2\log950\), the preceding proof with these two bounds applies for \(q\ge950\).

\section{Shortcuts on open paths in dimension five}\label{sec:soft}

Let \(d=5\), \(q\ge225\), and fix \(\beta>0\) with \(\theta\le0.001\).
We prove the arm bound with exponent \(\log 2/\log 3\). A shortest open path
allows us to keep the probability of opening its edges. A vertex adjacent to
several points of the path can still have the path color, but then some of
its incident edges may have to stay closed. We use this cost to reduce the
Green quadratic form.

\subsection{Enlarging the bonds and counting the paths}

Put
\[
 \beta_*=\frac{\log q}{ad},\qquad b=\max\{\beta,\beta_*\},
 \qquad p_b=1-e^{-b}.
\]
Keep the torus spins at \(\beta\). Use the same independent uniforms on
matching edges to open them at thresholds \(p\) and \(p_b\), leaving
nonmatching edges closed. The original arm implies an enlarged arm.
By color symmetry it suffices to bound the probability of an enlarged arm
with root color zero and multiply by \(q\) once.

Set \(n=20\) and \(R_j=20\cdot3^j\). At fixed \(K\ge0\) take the torus
side greater than \(10R_K\), so the ball and its neighbors lift to the
lattice. Choose a shortest enlarged open path from the origin to
\(\partial B_{R_K}\), stopped at first hit. Each subpath is shortest between
its ends in either direction, since a shorter route would yield a shorter
arm after erasing loops and truncating at the first sphere hit.

For a path with ends at distance \(R_{j+1}\), take from each end the
subpath up to the first displacement of distance \(R_j\) from that end.
These children lie in balls separated by at least \(R_{j+1}-2R_j=R_j\).
Iterate and keep the first \(n\) sites of each path at height zero.
Let \(A\) be the resulting union of \(L=2^K\) leaf segments, of total
size \(N=nL\). All these sites have the root color.

Starting with the origin, each split requires one displacement vector
to specify the far end of the parent and hence the two starting points
of its children. At radius \(R\) there are at most
\(2^5\binom{R+4}{4}\le(4/3)(R+2.5)^4\) vectors by signs, weak compositions
and the arithmetic-geometric mean inequality. Each leaf has at most
\(10\cdot9^{18}\) nonbacktracking descriptions. There are \(L2^{-j-1}\)
splits at height \(j+1\), with \(R_{j+1}+2.5\le62.5\cdot3^j\).
Since the sums of \(2^{-j-1}\) and \(j2^{-j-1}\) over \(j\ge0\) both
equal one, the number of descriptions is at most \(e^{HN}\), where
\[
 H=\frac{\log(4/3)+4\log(62.5)+4\log3+\log10+18\log9}{20}<3.155 .
\]
We bound the probability for each realizable description using only
necessary conditions on its retained segments and their neighbors.

\subsection{Two fields for the same event}

Fix such a description. Write \(u=\1_A\), let \(Q\) be the event of color
zero throughout \(A\), and let \(m\) count lattice edges internal to \(A\).
Take a finitely supported \(\nu\ge0\) on \(A^c\) of mass at most \(N\).
For \(z>0\) put
\[
 f=u-\nu,\qquad g=\frac{\langle f,Gf\rangle}{N},\qquad
 W=\1_Q e^{-Jz\langle\nu,X\rangle},\qquad \eta=0.999 .
\]
The field estimate of Section~\ref{sec:field} gives both bounds
\begin{equation}\label{soft:fields}
 \begin{split}
 \limsup_T E_T W &\le \exp\{(aJN/2)(z^2g-2\eta z)\},\\
 \limsup_T E_T W &\le q^{-N}\exp\{(aJN/2)(1+z^2g-2\eta z)\}.
 \end{split}
\end{equation}
Indeed, use the fields \(Jzf\) and \(J(zf-Du)\), where \(D=I-P\).
Both sums are in \([0,JzN]\), so restoring the mean in the Gaussian
bound costs at most \(a\theta JzN\) in the exponent. For the first field,
on \(Q\) we have
\(\langle f,X-1/q\rangle\ge aN-\langle\nu,X\rangle\).

For the second field, condition on exterior spins and first omit the
exterior term \(-Jz\nu\). Remove exterior-only edges from the spin weights.
The conditional probability of \(Q\) then has numerator
\(\exp(\beta m+J\langle\1_{A^c}Pu,X\rangle)\).
For the conditional expectation of the centered field exponential use
the same denominator. In its numerator insert independent uniform spins
on \(A\) and apply Jensen's inequality. The interior field has mean zero,
each incident edge matches with mean \(1/q\), and the exterior field is
\(JPu\) on \(A^c\). Thus if \(\ell\) edges leave \(A\), this numerator
is at least
\[
 q^N\exp\{\beta(m+\ell)/q+J\langle\1_{A^c}Pu,X-1/q\rangle\}.
\]
Since \(J\sum_{A^c}Pu=\beta\ell\), the ratio to the numerator for \(Q\)
is at least \(q^N e^{-a\beta m}\). Restoring the omitted term contributes
at least \(e^{-Jz\langle\nu,X\rangle}\). Averaging now gives a lower bound
\(q^N e^{-a\beta m} E_T W\) on the unconditional field expectation.
On the other hand \(GDu=u\) and \(\langle f,u\rangle=N\), so
\[
 N^{-1}\langle zf-Du,G(zf-Du)\rangle
 =z^2g-2z+1-\frac{2m}{MN}.
\]
The last term in the Gaussian exponent cancels the loss \(a\beta m\),
proving the second bound in \eqref{soft:fields}.

\subsection{The penalty at an exterior vertex}

In the enlarged configuration the \((n-1)L\) segment edges must be open.
The other \(cN=m-(n-1)L\) internal edges join nonconsecutive sites
of the same segment. Each such chord must be closed by minimality.
An exterior vertex \(w\) adjacent to \(k=k_w>0\) sites of \(A\) touches
only one segment. Let \(s=s_w\) count unordered pairs of these sites
exactly two steps apart on the segment. Their indices all have the same
parity, so \(s\le k-1\). Two open contacts at \(w\) must form such a pair
or they would shorten the path. Three open contacts are impossible.
Given the spins, on \(Q\) with \(X_w=1\) the allowed subsets therefore
have probability at most \(e^{-\delta_w}\), where
\[
 t=e^b-1,\qquad \delta_w=kb-\log(1+kt+st^2).
\]
If \(X_w=0\) all these edges are closed automatically.

Set \(\lambda_w=1-\sqrt{k+2s}/k\) at each such vertex and zero elsewhere,
and put \(\nu(w)=\lambda_w(Pu)(w)\). Since
\(k^2-k-2s\ge(k-1)(k-2)\), we have \(0\le\nu\le Pu\), as required
in \eqref{soft:fields}. For \(0<z\le0.52\) we claim
\[
 Jz\nu(w)=\beta z(k-\sqrt{k+2s})\le\delta_w .
\]
Indeed \(b\ge\beta_*>1\), so it suffices to bound
\(\log(1+kt+st^2)\) by \(b(0.48k+0.52\sqrt{k+2s})\).
We may omit \(k=1\) and \((k,s)=(2,1)\), where \(\lambda_w=0\).
At \(b=1\), \(t<1.719\), and for \(k\ge4\) the logarithm is at most
\(\log(4.68k)\le0.48k+0.52\sqrt{k}\) by checking \(k=4\) and comparing
derivatives. For \(k=3\) and \(s=0,1,2\) it is less than
\(1.82,2.22,2.50\), respectively, and for \((k,s)=(2,0)\) it is less
than \(1.50\). Each bound is below the required value. The derivative
in \(b\) is
\[
 \frac{(1+t)(k+2st)}{1+kt+st^2}
 \le 2+\frac{k-2}{1+(k-1)t}<2.59 ,
\]
since it increases in \(s\) and the polynomial at \(s=k-1\) factors as
\((1+t)(1+(k-1)t)\). For \(s\ge1\) the required slope is at least
\(1.44+0.52\sqrt5>2.59\). For \(s=0\) the derivative is at most
\(1+1/t<1.59\), which suffices even for \(k=2\).

The segment edges, chords and sets of edges at distinct exterior contacts
are disjoint. Conditional independence given the spins thus bounds the
probability of the necessary conditions, including \(Q\), by
\begin{equation}\label{soft:bonds}
 p_b^{(n-1)L}e^{-bcN}E_T W
\end{equation}
after averaging over the original spin law.

\subsection{Controlling pairs at distance two}

Write \(h=h_1=G(0,0)-1\), with \(h_j\) as in Section~\ref{sec:induced}.
The choice of \(\nu\) gives
\begin{align*}
 \langle u,Gu\rangle-\langle f,Gf\rangle
 &\ge \sum_w (2\lambda_w-\lambda_w^2)(Pu)(w)(Gu)(w)\\
 &\ge \frac hM\sum_{w:\,k_w>0}(k_w^2-k_w-2s_w),
\end{align*}
where the last sum is over exterior contacts. For the first inequality
apply \(2\lambda_x\lambda_y\le\lambda_x^2+\lambda_y^2\) in
\(\langle\nu,G\nu\rangle\) and use \(GPu=Gu-u\). For the second use
\((Gu)(w)\ge k_wh\) and \((Pu)(w)=k_w/M\).

Within a segment, consider ordered pairs \(x,y\) more than two path steps
apart. If their lattice distance is two, the first step of the walk gives
\[
 G(x,y)\le h_3+\frac hM\,\#\{w:w\sim x,\ w\sim y\},
\]
since each neighbor of \(x\) is at distance one or three from \(y\).
Each exterior common neighbor contributes exactly
\(k_w^2-k_w-2s_w\) such ordered pairs, accounted for by the preceding
gain. For \(w\in A\) let \(r\) count incident chords and \(l\le2\)
incident segment edges. Pairs using two segment edges have path separation
two, so at most \(r(r+2l-1)\le(M+1)r\) ordered pairs remain.
Summing \(r\) gives \(2cN\). The chords themselves add at most \(2hcN\)
to the cost of using \(h_3\) for all pairs more than two steps apart.

Fix a retained vertex. At each ancestral split of height \(j+1\)
the opposite child contains \(n2^j\) retained vertices at distance
at least \(R_j\) from it.
By the \(3.2/r^3\) bound of Section~\ref{sec:induced}, the contribution
from other leaves to its Green row is at most
\[
 \sum_{j\ge0}\frac{3.2n2^j}{R_j^3}
 =\frac{3.2n}{20^3}\frac{27}{25}<0.009.
\]
The average counts per vertex of sites one and two steps away on its
segment are \(2-2/n\) and \(2-4/n\). Including the diagonal \(1+h\)
and the remaining \(n-5+6/n\) sites gives
\[
 g\le 1+2.9h+1.8h_2+15.3h_3+0.009+2hc(2+1/M).
\]

By Section~\ref{sec:numbers}, \(h<0.160\) and \(h_3<0.024\).
We have \(h_2=G(e_1+e_2,0)\) by first entrance to the sphere and the
two-coordinate comparison. Indeed, condition on the times of steps
on either of the first two axes, leaving the choice between them
unrevealed, and condition on all other steps. The sum and difference
of the two coordinates are independent simple walks at these times.
For sum two, difference zero is at least as likely as difference two.
Also \(G(2e_1,0)\ge h^2/(1+h)\) by first hitting \(e_1\).
Recursion at \(e_1\) now gives
\[
 8h_2=9h-1-G(2e_1,0)\le9h-1-\frac{h^2}{1+h}<8\cdot0.053.
\]
Consequently \(g\le g_0+2hc(2+1/M)\) with \(g_0=1.94\), since
\(1+2.9\cdot0.160+1.8\cdot0.053+15.3\cdot0.024+0.009=1.9356\).

\subsection{Uniformity in the coupling and number of colors}

Choose \(z=\eta/g_0<0.52\). In either bound in \eqref{soft:fields}
the excess over using \(g_0\) costs at most
\(a\beta z^2 h(2M+1)c\le bc\) per site in the exponent, since
\(21\cdot0.160<1.94^2\). This is covered by the chord factor in
\eqref{soft:bonds}. Write \(\rho=\eta^2/g_0\). The logarithm per
site of the limiting upper bound for a description is therefore at most
\[
 (1-1/n)\log p_b-
 \max\{ad\beta\rho,\ \log q-ad\beta(1-\rho)\}.
\]
The two affine costs coincide at \(\beta_*\). Below it \(p_b\) is constant
and the second cost decreases. Above it the derivative of \(\log p_b\)
is \(1/(e^\beta-1)\le1/\beta\le ad\rho\), since \(\rho\log q>1\).
Thus the maximum of the displayed bound occurs at \(\beta_*\).

At \(q=225\), \(5.416<\log q<5.417\) gives \(1<\beta_*<1.09\).
As \(e^{1.09}<2.98\), we have \(p_{\beta_*}<99/149\), where
\(p_{\beta_*}=1-e^{-\beta_*}\). Using
\(\log(149/99)\ge2(25/124+(25/124)^3/3)>0.408\), we obtain
\begin{align*}
 H+(1-1/n)\log p_{\beta_*}&<3.155-0.95\cdot0.408<2.768,\\
 \rho\log q&>0.998001\cdot5.416/1.94>2.785 .
\end{align*}
All decimal logarithm comparisons here can be checked by reducing
arguments by powers of two to \(x\in[1,2]\) and summing
\(2\sum_{i=0}^{12}v^{2i+1}/(2i+1)\) with \(v=(x-1)/(x+1)\).
The error is at most \(2v^{27}/(27(1-v^2))\) per reduced logarithm.
For \(y=\log q\) we have
\[
 0<\frac{d\beta_*}{dy}=\frac{\beta_*}{y}
 \left(1-\frac{y}{q-1}\right)\le\frac{\beta_*}{y}.
\]
Thus \(\beta_*>1\) persists and the derivative of
\(H+(1-1/n)\log p_{\beta_*}\) is at most \(1/y<\rho\).
The gap exceeds \(0.01\)
throughout \(q\ge225\).

Summing over the finitely many descriptions at fixed \(K\) before
letting the radius grow gives
\[
 \limsup_T\Pr_T(D_{R_K})\le q\exp(-0.01\cdot20\cdot2^K).
\]
For \(R_K\le r<R_{K+1}\) we have \(D_r\subset D_{R_K}\) and
\(2^K>(r/60)^{\log2/\log3}\). Enlarging the prefactor for \(r<20\)
gives the required bound whenever \(\theta\le0.001\).
Lemma~\ref{lem:onset} yields the three phase conclusions and the
critical free arm bound with exponent \(\log 2/\log 3\).

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Section~\ref{sec:adaptive} covers \(d\ge27\), Section~\ref{sec:cuts} covers \(d=3\), and Section~\ref{sec:four} covers \(d=4\). For \(5\le d\le26\), apply Theorem~\ref{induced:criterion} with the choices in Appendix~\ref{sec:numbers}. This gives all the claimed exponential bounds. The remaining values \(225\le q\le246\) in dimension five follow from Section~\ref{sec:soft}.
\end{proof}

\appendix
\section{Arithmetic for the induced paths}\label{sec:numbers}
For each \(4\le d\le39\), take \(n=14\) in dimension four, \(22\) in dimension five, and \(d^2\) thereafter. Evaluate \eqref{eq:walksum}, \eqref{induced:H} and \eqref{induced:g} in that order. Here are upper bounds for the two smallest dimensions, rounded outwards.
\[
\begin{array}{c|rrrr|rr|r}
d&U_1&U_2&U_3&U_4&H&g&q_{\rm path}\\ \hline
4&.240377&.102753&.062909&.045885&2.836965&2.447196&1050\\
5&.156431&.047551&.022394&.013513&2.946387&1.865684&247
\end{array}
\]
The rounded entries here are for display. We use the following calculation at full precision. For \(6\le d\le26\), \(q_{\rm path}\) is exactly the entry \(q_0(d)\) in Theorem~\ref{thm:main}. In dimensions \(27\) through \(39\), respectively, the same calculation gives
\[
94,\ 96,\ 98,\ 100,\ 102,\ 104,\ 106,\ 108,\ 110,\ 112,\ 114,\ 116,\ 118.
\]
These extra rows check the estimates on the full range of the criterion. They are superseded by Section~\ref{sec:adaptive}. In every row from dimension five onwards \(U_1<0.160\).

\paragraph{Integer calculation.}
Start with a single walk of length zero in zero dimensions. To insert an axis with prescribed displacement \(e=0,1\), sum over \(l=e,e+2,\ldots,t\), multiplying the old count for \(t-l\) by \(\binom tl\binom l{(l+e)/2}\). Use displacement one on the first \(k\) axes. Normalize by \(M^t\) and sum through \(2m_0-2-(k\bmod 2)\) in steps of two, starting at \(k\). Add the tail in \eqref{eq:walksum}. Bound square roots from above by rounding up to multiples of \(10^{-30}\) using integer square roots and an exact square comparison.

For a logarithm reduce its argument by powers of two to \(1\le z\le2\). Write \(v=(z-1)/(z+1)\). Sum \(2v^{2i+1}/(2i+1)\) for \(0\le i<36\), rounding each term down in units of \(10^{-30}\). The tail is at most \(9/(4\cdot73\cdot3^{73})<10^{-30}\). Adding 37 units encloses the logarithm from above. Use the lower endpoint for a subtracted logarithm. Round the four \(U_k\), then \(H,g\), then \(X=Hg/0.999^2\) upwards in units of \(10^{-16}\). With these upper estimates one checks
\[
 \log(q_{\rm path}-1)\le X<\log q_{\rm path}.
\]
Only the strict upper comparison is needed. The first inequality concerns the rounded score for this choice of parameters.

\paragraph{Reproducibility.}
The \href{https://github.com/PeaBrane/peabrane.github.io/tree/cc223c8e19360217cc9d338aeb379c9b34c962fc/files/potts-discontinuity-checks}{two checkers and all 36 rows} are archived in the public site repository at commit
\texttt{cc223c8e19360217cc9d338aeb379c9b34c962fc}.
The program \texttt{check.py} implements the rational calculation just described. The second program, \texttt{enclose.py}, multiplies the positive coefficient series in \eqref{eq:walksum} directly, using 45-digit decimal arithmetic rounded upwards. It takes the next larger representable number for correctly rounded square roots and logarithms, and the next smaller one for a subtracted logarithm or to certify the strict comparison. Both computations give the same sufficient integers. Neither calculation is needed for the estimates in Sections~\ref{sec:adaptive} and \ref{sec:cuts}.

\section*{AI assistance}
AI tools were used to develop the proofs, write the arithmetic checkers, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}